\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\D}{\mathcal D}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\e}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\suf}{\mathcal T}
\newcommand{\both}{\mathcal B}
\title{Counting powers of two with few odd decimal digits}
\author{Bogdan Dumitru}
\date{}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\hypersetup{hidelinks,pdftitle={Counting powers of two with few odd decimal digits},
  pdfauthor={Bogdan Dumitru}}
\begin{document}
\maketitle

\begin{abstract}
For each fixed integer $K\ge0$, we prove that the number of exponents
$1\le n\le X$ for which $2^n$ has at most $K$ odd decimal digits is
$O_K(X^{0.55635})$. Each odd digit records a carry from a digit of
$2^{n-1}$ that is at least five. We restrict two blocks of digits of
$2^{n-1}$. The trailing block selects exponent classes. Within each
class we test overlapping triples in the second block with a positive
trigonometric polynomial. A bound for quadratic exponential sums
gives a power saving over the count from the trailing block alone.
We also determine the exponential growth rate of the largest residue
class of words in a family of $p$-adic digit systems.

For $K=0$ we verify that the solutions through $n=10^{21}+1$ are
$n=1,2,3,6,11$. We prove finiteness for any fixed bound on the number
of nonzero base-$5$ digits of $\lfloor(n-1)/4\rfloor$. Any further
solution requires at least 13 such digits. Finiteness for unrestricted
exponents remains open.
\end{abstract}

\section{Introduction}

The powers $2,4,8,64,2048$ have only even decimal digits.
\href{https://oeis.org/A068994}{OEIS A068994} asks whether there
are any others. For an integer $K\ge0$ let
\[
 S_K(X)=\#\{1\le n\le X\mid 2^n\text{ has at most }K
             \text{ odd decimal digits}\}.
\]
\begin{theorem}\label{thm:all-even}
For each fixed integer $K\ge0$ and all $X\ge2$,
\[
 S_K(X)\ll_K X^{0.55635}.
\]
\end{theorem}
For $K=0$ the bound still permits infinitely many powers with all
digits even.

\subsection{Carries and two blocks of digits}
We index decimal digits from the units digit, writing
$x=\sum_{i\ge0}x_i10^i$ for a nonnegative integer $x$.
When $x$ is doubled, the digit at index $i+1$ is odd if and only if
there is a carry from index $i$. A carry occurs when $x_i\ge5$,
regardless of the carry into that digit. The units digit of $2x$ is
even, and a final carry contributes a leading one. Hence
\begin{equation}\label{eq:double}
 \#\{\text{odd digits of }2x\}=\#\{i\ge0\mid x_i\ge5\}.
\end{equation}
Set $m=n-1$, let $D=\{0,1,2,3,4\}$ and write $\A$ for the nonnegative
integers with all decimal digits in $D$. The conjecture is that
$2^m\in\A$ holds only for $m=0,1,2,5,10$.

For example, the odd digit of $2^7=128$ comes from the tens digit
of $2^6=64$. Subtracting $50$ gives $14$, with both digits in $D$.
In general we prescribe the locations of the digits outside $D$
in the blocks we test and subtract five at each such location.
There is no borrow. We therefore count exponents for which specified
digits of $2^m-\tau$ lie in $D$, uniformly in the integer shift $\tau$.

For $m\ge J$ the last $J$ digits of $2^m$ have period
$4\cdot5^{J-1}$ in $m$. We choose $N=5^{J-1}$ so that $[N,5N)$
contains one period. The last $J$ digits of $2^m-\tau$ form a word
congruent to $-\tau\bmod 2^J$.

The average class size among the $5^J$ words over $D$ is $(5/2)^J$.
This average suggests the exponent
$\log_5(5/2)=1-\log_5 2$ for a count based on the trailing digits.
The next theorem quantifies how much a second block reduces that count.

\begin{theorem}[two blocks]\label{thm:blocks}
For a sufficiently large integer $J$, put
\[
 N=5^{J-1},\qquad w=\lfloor J/2\rfloor,\qquad s=J-w,\qquad
 b=2s+w,\qquad h=\lfloor 3w/50\rfloor .
\]
For $\tau\in\Z$ and $N\le m<5N$, read the $b$ digits of the least
nonnegative residue of $2^m-\tau$ modulo $10^b$, with leading zeros.
Let $\suf_J(\tau)$ consist of those $m$ for which the digits of
this residue at indices $0,\ldots,J-1$ lie in $D$. Let $\both_J(\tau)$ consist
of those $m\in\suf_J(\tau)$ for which the digits at indices
$b-2h-1,\ldots,b-1$ also lie in $D$. The intervening digits are unrestricted.

For any residue class $C$ modulo $4\cdot5^{s-1}$ meeting $\suf_J(\tau)$,
\[
 \frac{|\both_J(\tau)\cap C|}{|\suf_J(\tau)\cap C|}
       \ll (2.007)^{-h}\ll N^{-0.01298}.
\]
Uniformly in $\tau$,
\[
 |\suf_J(\tau)|\gg N^{0.56932},\qquad
 |\both_J(\tau)|\ll N^\alpha,\qquad
 \alpha=\log_5(2.500012)-\tfrac3{100}\log_5(2.007)<0.55635 .
\]
\end{theorem}

The lower bound counts exponents passing the trailing block test.
Digits above that block may still exclude any of them. The second
block has $2h+1=0.06J+O(1)$ digits and ends at index
$b-1=\tfrac32J+O(1)$. Since we test $O(J)$ digits in all, the number
of shifts needed for at most $K$ exceptions is $O_K(J^K)$. The strict
inequality for $\alpha$ absorbs this factor.

To see why these two blocks can be tested together, fix a class $C$
as in the theorem. The lowest $s$ digits are constant on $C$.
The binomial expansion of $2^m$ along the progression $C$ is linear
in the progression parameter at precision $10^J$ and quadratic at
precision $10^b$. Thus the remaining $w$ trailing digits impose an
affine congruence, while the Fourier terms for the second block give
quadratic exponential sums subject to this congruence.
Section~\ref{sec:reduction} counts the allowed words in the congruence.
Section~\ref{sec:quadratic} bounds the sums by a fourth moment.
In Section~\ref{sec:blocks} we test consecutive triples starting
two places apart.
The spacing lets us determine the power of $5$ in each frequency and
apply the quadratic bound before summing the errors.

\subsection{One block and finite searches}

For a single block we can determine the exponential rate of the
largest class of words by an argument independent of the numerical
estimates above. We allow leading zeros in words of fixed length.

\begin{theorem}[one trailing block]\label{thm:sharp}
For fixed $K\ge0$ and $\delta>0$, the number of decimal words of length
$j$ congruent to $u$ modulo $2^j$ with at most $K$ digits $\ge5$ is
\[
 \ll_{K,\delta} \big((5/2)5^\delta\big)^j
\]
uniformly in $u$ and $j\ge1$. Consequently
$S_K(X)\ll_{K,\e} X^{1-\log_5 2+\e}$ for all $\e>0$.
\end{theorem}

For $K=0$ the largest class has size $(5/2)^{j+o(j)}$ by
Theorem~\ref{thm:dim} in Section~\ref{sec:sharp}.
Theorem~\ref{thm:all-even} uses the finite estimates of
Sections~\ref{sec:reduction}--\ref{sec:blocks} and is independent of
the dimension theorem. A longer calculation with the same decimal
word counts gives explicit constants.

\begin{theorem}[explicit bounds]\label{thm:explicit}
Let $\theta=0.56932344305$. For $N\ge5$,
\[
 \#\{0\le m\le N\mid 2^m\in\A\}\le11N^\theta+\log_5 N+2.
\]
For any integer $K\ge0$, the number of $0\le m\le N$ for which $2^m$
has at most $K$ digits $\ge5$ is at most
\[
 84\,(\log_5 N+2)^K N^\theta+\log_5 N+2 .
\]
\end{theorem}

For $m>0$ the units digit of $2^m$ cycles through $2,4,8,6$. Thus
$2^m\in\A$ requires $m=r+4u$ with $r\in\{1,2\}$ and $u\ge0$.
Each additional base-$5$ digit of $u$ determines one further decimal
digit in the periodic ending. We use this correspondence in two
searches with different restrictions.

\begin{theorem}[sparse exponents]\label{thm:sparse}
For each integer $H\ge0$ there is an effective upper bound on the
positive integers $m=r+4u$ with $r\in\{1,2\}$, $2^m\in\A$ and at most
$H$ nonzero base-$5$ digits in $u$. Among all such exponents with at
most $12$ nonzero digits in $u$, the solutions are $m=1,2,5,10$.
\end{theorem}

\begin{theorem}[bounded exponents]\label{thm:comp}
There is no $m$ with $10<m\le10^{21}$ and $2^m\in\A$.
Equivalently, $2^n$ has an odd digit for $11<n\le10^{21}+1$.
\end{theorem}

Section~\ref{sec:sparse} treats bounded digit counts in $u$ without
a cutoff on $m$. Section~\ref{sec:comp} treats the entire interval
$0\le m\le10^{21}$. Section~\ref{sec:limits} identifies a sufficient
fourth-moment estimate for unrestricted finiteness and explains why
the quadratic argument falls short of that range.

The accompanying
\href{https://github.com/bogdan27182/finiteness_power_of_two}{GitHub~repository}
contains the Lean formalization, numerical certificates, search programs
and their output.

\subsection{Related work}

In earlier work \cite{Dum}, the author proved by a shrinking-target
argument that the set of initial phases producing infinitely many such
powers has Lebesgue measure zero, and checked the exponents up to
$10^{15}$. A companion paper \cite{DumZero} applies
related trailing-digit methods to powers of two without a decimal zero.

Aaronson \cite{Aar} describes Kuperberg's congruence observation, a
search by residue classes and Crowley's computation through $10^{21}$.
Section~\ref{sec:comp} gives an independent verification at that bound.

For powers of two whose ternary expansion omits the digit 2,
Narkiewicz \cite{Nark} obtained the counting exponent $\log_3 2$
(see also Lagarias \cite{Lag}). Holdum, Klausen and Rasmussen
\cite[Theorem~2.13]{HKR} gave an explicit bound at this exponent.
Yu \cite{Yu} proved a bound with exponent $\log_3 2-\delta$ for some
$\delta>0$ using Fourier decay. In the decimal problem the base shares
a prime factor with the powers, and the sizes of the residue classes
of allowed words vary. Dimitrov and Howe \cite{DH} determine the
powers of two that are sums of at most 25 distinct powers of three.
The sparsity condition in Theorem~\ref{thm:sparse} applies to the
exponent.

Noda \cite{Noda} asks for an upper bound on weighted counts of decimal
endings of powers of two. Corollary~\ref{cor:noda} proves the proposed
bound when the weight is the indicator of a digit set. The argument
uses a dimension formula for digit measures on $\Zp$ with equal digit
probabilities. Hare and V\'avra \cite{HV} study self-similar measures on
$\Zp$. Hochman \cite{Hoc} and Shmerkin \cite{Shm} develop entropy and
$L^q$ methods for self-similar measures on the real line. Rapaport and
Varj\'u \cite{RV} use entropy methods over fields of Laurent series.

\section{Counting admissible endings}\label{sec:reduction}

For $j\ge1$ put $P_j=4\cdot5^{j-1}$. The following description of
the last $j$ digits separates the condition modulo $2^j$ from the
choice of exponent modulo $P_j$.

\begin{lemma}\label{lem:period}
An integer $0\le W<10^j$ occurs as $2^m\bmod 10^j$ for $m\ge j$
if and only if $2^j\mid W$ and $5\nmid W$. Each such $W$ corresponds
to one exponent class modulo $P_j$.
\end{lemma}
\begin{proof}
For $m\ge j$ the residue is zero modulo $2^j$ and a unit modulo $5^j$.
The order of 2 modulo 5 is 4, and $2^4-1=15$ contains one factor of 5.
Raising $1+5^j u$ with $5\nmid u$ to the fifth power increases the
valuation of the difference from 1 by one. Induction therefore gives
$\operatorname{ord}_{5^j}(2)=P_j$. As $m$ runs through a period,
$2^m$ runs through the units modulo $5^j$ once. The Chinese remainder
theorem gives the assertion.
\end{proof}

We identify a decimal word with its integer value when the length is
specified. For $j\ge0$ write
\[
 \A_j=\left\{\sum_{i=0}^{j-1}a_i10^i\ \middle|\ a_i\in D\right\},
 \qquad f_j(u)=\#\{W\in\A_j\mid W\equiv u\pmod{2^j}\}.
\]
Put $M_j=\max_{u\bmod2^j}f_j(u)$. We have $\A_0=\{0\}$ and
$f_0=1$. The next bound converts counts of
words into counts of powers on an arbitrary initial interval.

\begin{lemma}\label{lem:reduce}
For $j\ge1$ let $F_{j,K}$ count the words of length $j$ divisible by
$2^j$ with at most $K$ digits $\ge5$. The number of $0\le m\le N$ for
which $2^m$ has at most $K$ digits $\ge5$ is at most
\[
 j+F_{j,K}\left\lceil\frac{N+1}{P_j}\right\rceil .
\]
In particular $F_{j,0}=f_j(0)\le M_j$.
\end{lemma}
\begin{proof}
Allow $j$ exceptions for $m<j$. For $m\ge j$ the last $j$ digits
inherit the restriction, and Lemma~\ref{lem:period} associates at
most one class modulo $P_j$ to each of the $F_{j,K}$ words.
A class contributes at most $\lceil(N+1)/P_j\rceil$ exponents.
\end{proof}

\subsection{Uniform bounds for individual residue classes}

Since $\sum_u f_j(u)=5^j$, the mean of $f_j$ is $(5/2)^j$. The second
block argument needs both an upper and a lower bound for $f_j(u)$
at the particular residue selected by a progression. Put
\begin{equation}\label{eq:level19}
 \lambda_-=2.499988,\qquad \lambda=2.500012 .
\end{equation}
Terminating decimals used as bounds denote exact rational numbers.
We claim that there are absolute positive constants $c_1,c_2$ with
\begin{equation}\label{eq:fib-size}
 c_1\lambda_-^j\le f_j(u)\le c_2\lambda^j
 \qquad (j\ge0,\ u\bmod 2^j).
\end{equation}

To remove the units digit $a$ of a word congruent to $u$ modulo
$2^{j+1}$, first require $a\equiv u\pmod 2$. The remaining word must
be congruent to $5^{-1}(u-a)/2$ modulo $2^j$. We use $(u-a)/10$ for
this quotient in the $2$-adic integers $\Z_2$. Viewing $f_j$ as a
function on $\Z_2$ depending on $u\bmod 2^j$, define
\[
 (Tg)(u)=\sum_{\substack{a\in D\\a\equiv u\bmod 2}}g((u-a)/10).
\]
Then $f_{j+1}=Tf_j$. Each parity has at least two representatives in
$D$, so $f_j$ is positive. Iteration through $j=20$ gives
\[
 \max_{u\bmod 2^{20}}\left|2f_{20}(u)/f_{19}(u)-5\right|
    =\frac{677}{29883391}<0.000024 .
\]
Appendix~\ref{app:certs} gives the integer comparisons. Thus $V=f_{19}$
satisfies $\lambda_-V\le TV\le\lambda V$. The operator $T$ preserves
order. Applying $T^j$ to $V/\max V\le1\le V/\min V$ proves
\eqref{eq:fib-size} with $c_1=\min V/\max V$ and $c_2=1/c_1$.
Section~\ref{sec:explicit} uses a longer iteration for the explicit
one-block bounds.

\subsection{Endings attained in a complete period}

For $m\ge j$, a word $W\in\A_j$ occurs as $(2^m-\tau)\bmod 10^j$
if and only if
\[
  W+\tau\equiv0\pmod{2^j},\qquad 5\nmid W+\tau .
\]
By Lemma~\ref{lem:period} each such word fixes one exponent class.
The first condition leaves $f_j(-\tau)$ words. To obtain a lower bound
after the second condition, choose $a\in D$ with $a+\tau$ even and
$5\nmid a+\tau$. At least two digits have the required parity and at
most one is excluded modulo 5. Writing $W=a+10X$ leaves
$f_{j-1}(-(a+\tau)/10)$ choices for $X$.
For $\tau=0$ the two possible units digits are 2 and 4.
Since $[N,5N)$ has length $P_J$ when $N=5^{J-1}$, we obtain
\begin{equation}\label{eq:actual-end}
 \lambda_-^{J-1}\ll |\suf_J(\tau)|\ll\lambda^J,\qquad
 |\suf_J(0)|= f_{J-1}(-1/5)+f_{J-1}(-2/5).
\end{equation}

\section{Quadratic sums over admissible words}\label{sec:quadratic}

On a progression that fixes the lowest $s$ digits, the remaining $w$
digits of the trailing block must form a word in one residue class
modulo $2^w$. For $0\le v<2^w$ we parametrize the words in that class by
\[
 Y_{w,v}=\{0\le y<5^w\mid v+2^w y\in\A_w\},\qquad |Y_{w,v}|=f_w(v).
\]
Section~\ref{sec:blocks} will change variables from the progression
parameter to $y$. The resulting phase has a quadratic term modulo $5^q$
and an arbitrary linear term modulo $5^w$. Write
$\ee(x)=\exp(2\pi i x)$, $\ee_Q(a)=\ee(a/Q)$ and put
\[
 W_{w,v}(A,B,q)=\sum_{y\in Y_{w,v}}\ee_{5^q}(Ay^2)\ee_{5^w}(By).
\]
We use the constants
\begin{equation}\label{eq:rates}
 \rho=1.41,\qquad \Lambda=1.001,\qquad g=(\rho/\lambda)^{1/4}.
\end{equation}

\begin{theorem}[uniform quadratic cancellation]\label{thm:quadratic}
For integers $1\le q\le w$, $0\le v<2^w$ and $A,B\in\Z$ with $5\nmid A$,
\begin{equation}\label{eq:weighted}
 |W_{w,v}(A,B,q)|\ll \lambda^w\Lambda^{w-q}g^{\lfloor q/2\rfloor}.
\end{equation}
In particular $|W_{w,v}|/f_w(v)\ll5^{-0.01440w}$ for $w/3\le q\le w$,
and at $q=w$ the ratio is $O(5^{-0.04447w})$.
All implied constants are absolute.
\end{theorem}

For Theorem~\ref{thm:blocks}, \eqref{eq:weighted} with $6/5$ in place
of $\Lambda$ suffices. We use the sharper value for the conditional
moments in Corollary~\ref{cor:moments}.

\subsection{Fourier sums over decimal words}

Once the lowest $\lceil q/2\rceil$ digits of a word are fixed, the
quadratic phase is linear in the remaining digits. To estimate a
linear sum, first observe that $5^{-1}\sum_{a=0}^4\ee(ax)$ has
absolute value $|\Phi(x)|$, where
\[
 \Phi(x)=\big(1+2\cos(2\pi x)+2\cos(4\pi x)\big)/5.
\]
For $t\in[0,1]$ summing independently over the $j$ digits gives
\[
 G_j(z,t)=5^{-j}\left|\sum_{X\in\A_j}\ee\big(X(z+t)/10^j\big)\right|
         =\prod_{i=1}^{j}|\Phi((z+t)/10^i)|.
\]
To impose a congruence modulo $2^j$ we will average over characters.
Their numerators $z$ with denominator $10^j$ fill one class modulo
$5^j$. We therefore consider
\[
 H_j(a,t)=\sum_{\substack{0\le z<10^j\\z\equiv a\bmod 5^j}}G_j(z,t),
 \qquad a\bmod 5^j.
\]
Both functions equal 1 at $j=0$. All norms in this section use
counting measure on the residue variable.

The real shift $t$ arises when we split a numerator of length $k+j$
as $z+10^k z'$ with $0\le z<10^k$. Its lowest $k$ digits give the
factor $G_k(z,t)$ and leave the shift $(z+t)/10^k$ for the remaining
product. Solving the congruence for $z'$ gives
\begin{equation}\label{eq:transfer}
 H_{k+j}(a,t)=
 \sum_{\substack{0\le z<10^k\\z\equiv a\bmod5^k}}
 G_k(z,t)H_j\left(2^{-k}\big((a-z)/5^k\big),(z+t)/10^k\right).
\end{equation}
The inverse of 2 in an argument of $H_j$ is taken modulo $5^j$.
Fix an integer $a$ and replace it by $a+5^ku$ in \eqref{eq:transfer}.
For each $z$ the first argument of $H_j$ runs through the classes
modulo $5^j$ once as $u$ varies, while the shift stays fixed.
Minkowski's inequality in $u$ gives
\begin{equation}\label{eq:coset-fourth}
 \left(\sum_{u\bmod5^j}H_{k+j}(a+5^ku,t)^4\right)^{1/4}
 \le H_k(a,t)\sup_{t'\in[0,1]}\|H_j(\cdot,t')\|_4 .
\end{equation}

\begin{lemma}[transfer estimates]\label{lem:transfer}
Uniformly in $j\ge0$ and $t\in[0,1]$,
\[
 \|H_j(\cdot,t)\|_\infty\ll\Lambda^j,\qquad
 \|H_j(\cdot,t)\|_4\ll\rho^{j/4}.
\]
Also $\|H_j(\cdot,t)\|_\infty\le (6/5)^j$ without a numerical certificate.
\end{lemma}
\begin{proof}
For $c=\cos(2\pi x)$,
\[
 |\Phi(x)|+|\Phi(x+1/2)|=\tfrac25\max\{|4c^2-1|,2|c|\}\le6/5.
\]
The two digits in \eqref{eq:transfer} for $k=1$ differ by five, giving
the elementary estimate by induction.

Taking the worst shift after each digit would lose the dependence
of the next shift on the current one. We retain this dependence by
recording which interval contains the shift, together with the residue
modulo $5^d$. Fix positive integers $d,M$ and $p\in\{4,\infty\}$.
Divide $[0,1]$ into the closed intervals
$I_i=[i/M,(i+1)/M]$, $0\le i<M$, with endpoints shared.
For $j\ge d$ the resulting $M5^d$ bounds are
\[
 E_j(i,a)=\sup_{t\in I_i}
  \left\|\left(H_j(a+5^dy,t)\right)_{y\bmod5^{j-d}}\right\|_p,
 \qquad 0\le a<5^d.
\]
For $0\le x<10M$ let $U_x$ be the upper bound for $|\Phi|$ on
$[x/(10M),(x+1)/(10M)]$ constructed in Appendix~\ref{app:certs}.
For a nonnegative vector $V$ indexed by the same pairs $(i,a)$ define
\begin{align}
 D_{i,u}(V)&=\sum_{\substack{0\le z<10\\ z\equiv u\bmod 5}}
 U_{i+Mz}\,V\left(\left\lfloor\tfrac{i+Mz}{10}\right\rfloor,
             2^{-1}((u-z)/5)\bmod5^d\right),\notag\\
 (\mathcal R_p V)(i,a)&=
 \left\|\left(D_{i,a+5^d b}(V)\right)_{0\le b<5}\right\|_p .
 \label{eq:operator}
\end{align}
To show $E_{j+1}\le\mathcal R_p E_j$, fix $t\in I_i$ and take a
lift $u=a+5^db$. Apply \eqref{eq:transfer} with $k=1$ to
$u+5^{d+1}y$. For each of its two digits $z$, the translate
$(z+t)/10$ belongs to $I_{\lfloor(i+Mz)/10\rfloor}$ and is independent
of $y$. The residue argument is
$2^{-1}((u-z)/5)+5^d2^{-1}y$ modulo $5^j$. As $y$ varies, it visits
each lift of $2^{-1}((u-z)/5)\bmod 5^d$ once. The triangle inequality in $y$ gives
$D_{i,u}(E_j)$ as an upper bound. Taking the norm over $b$ and then
the supremum over $t$ proves the assertion.

For each of the two norms, Appendix~\ref{app:certs} constructs a
positive integer vector $V$ and verifies an inequality at each $(i,a)$.
\begin{equation}\label{eq:witnesses}
 \begin{array}{ll}
  (\mathcal R_4 V)(i,a)^4\le\rho V(i,a)^4
     & (d,M)=(6,100),\\
  (\mathcal R_\infty V)(i,a)\le\Lambda V(i,a)
     & (d,M)=(7,10).
 \end{array}
\end{equation}
Both operators preserve order and are positively homogeneous.
Since $V$ is positive, $E_d\le C V$ for some $C$. Iteration gives
$E_j\le C\rho^{(j-d)/4}V$ for $p=4$ and $E_j\le C\Lambda^{j-d}V$
for $p=\infty$. Combining the finitely many classes and increasing
the constants to cover $j<d$ proves the lemma.
\end{proof}

\subsection{From the fourth moment to the quadratic bound}

\begin{proof}[Proof of Theorem~\ref{thm:quadratic}]
Put $r=\lceil q/2\rceil$, $\ell=\lfloor q/2\rfloor$, $n=w-q$ and
$M=w-r=n+\ell$. Substitute $X=v+2^w y$ in $W_{w,v}$.
Since $y\equiv 2^{-w}(X-v)\pmod{5^w}$, the phase becomes a constant
of modulus one times $\ee_{5^q}(\widetilde A X^2)\ee_{5^w}(\widetilde B X)$,
where $\widetilde A\equiv 2^{-2w}A\pmod{5^q}$ is a unit modulo 5.
Write $X=x+10^r z$ with $x\in\A_r$, $z\in\A_M$.
The congruence $X\equiv v\pmod{2^w}$ requires
$x\equiv v\pmod{2^r}$ and $z\equiv(v-x)/10^r\pmod{2^M}$ in $\Z_2$.
Since $2r\ge q$, the term in $z^2$ vanishes modulo $5^q$.
The remaining dependence on $z$ is linear,
with frequency $\omega(x)/5^M$, where
\[
 \omega(x)\equiv 5^n 2^{r+1}\widetilde A x+2^r\widetilde B \pmod{5^M}.
\]
Expand the congruence on $z$ in characters modulo $2^M$. For a character
$h\bmod2^M$, the sum over its $M$ free digits has absolute value
\[
 5^M\prod_{j=0}^{M-1}
 |\Phi(10^j(\omega(x)/5^M+h/2^M))|.
\]
As $h$ varies, $z'=2^M\omega(x)+5^M h\bmod 10^M$ runs through
one residue class modulo $5^M$. The product is $G_M(z',0)$, so the
factor $2^{-M}$ from character orthogonality and the triangle
inequality give
\[
 |W_{w,v}|\le (5/2)^M
       \sum_{\substack{x\in\A_r\\x\equiv v\bmod2^r}} H_M(2^M\omega(x),0).
\]
To apply \eqref{eq:coset-fourth}, observe that $2^M\omega(x)$ belongs
to a fixed class modulo $5^n$. Subtracting the constant term and
dividing by $5^n$ leaves a unit multiple of $x$ modulo $5^\ell$.
This residue determines the lowest $\ell$ digits of $x$ successively.
Indeed, after removing $i$ digits and dividing by $5^i$, the next digit
has coefficient $2^i$ modulo 5 and $D$ represents all residues modulo 5.
If $r=\ell+1$, the condition modulo $2^r$ fixes the parity of the
remaining digit, leaving at most three choices.

Thus each argument of $H_M$ occurs at most three times among the
$f_r(v)$ terms. Applying H\"older's inequality to the sum over $x$ and
then using \eqref{eq:coset-fourth} with $k=n$, $j=\ell$ bounds that
sum by
\[
 3^{1/4} f_r(v)^{3/4}\|H_n(\cdot,0)\|_\infty\sup_t\|H_\ell(\cdot,t)\|_4 .
\]
By \eqref{eq:fib-size} and Lemma~\ref{lem:transfer} this gives
\[
 |W_{w,v}|\ll(5/2)^M\lambda^{3r/4}\Lambda^n\rho^{\ell/4}
 \le \lambda^w\Lambda^n g^\ell ,
\]
since $M+r=w$, $r\ge\ell$ and $5/2\le\lambda$.
For the normalized estimate put $\theta=q/w$. Up to an absolute factor,
the ratio to $f_w(v)$ is bounded by $\exp(w\mathcal L(\theta))$, where
\begin{equation}\label{eq:normalized}
 \mathcal L(\theta)=\log(\lambda/\lambda_-)
     +(1-\theta)\log\Lambda+\tfrac{\theta}{8}\log(\rho/\lambda).
\end{equation}
The method in Appendix~\ref{app:certs} gives
$-\mathcal L(1/3)/\log 5>0.01440$, $-\mathcal L(1)/\log 5>0.04447$
and $\mathcal L(0.014)<0$. Since $\mathcal L$ is affine and decreasing,
these comparisons prove the stated estimates and give a uniform
exponential saving for $0.014w\le q\le w$.
\end{proof}

\section{Testing a second block of digits}\label{sec:blocks}

\subsection{The progression determined by the lowest digits}

For the moment let $1\le w\le J/2$ and $s=J-w$. Choose a class $C$
modulo $P_s$ on which the lowest $s$ digits of $2^m-\tau$ lie in $D$
for $m\ge s$. Write $m_0$ for the least member of
$C\cap[5^{J-1},5^J)$. Since $P_J/P_s=5^w$, the exponents in this
intersection are
\[
 m=m_0+tP_s,\qquad 0\le t<Q,\qquad Q=5^w .
\]
We take $J$ large enough that $m_0\ge2s+w$. Write
$2^{P_s}=1+5^s H$, where $5\nmid H$ by Lemma~\ref{lem:period} at
depth $s+1$. The first two terms of the expansion of $(1+5^s H)^t$
determine the remaining $w$ digits of the trailing block.

\begin{lemma}\label{lem:progression}
There are integers $v,c,d$, with $0\le v<2^w$ and $5\nmid c$, such that
\[
 m_0+tP_s\in\suf_J(\tau) \quad\Longleftrightarrow\quad
       (ct+d\bmod Q)\in Y_{w,v}.
\]
In particular $|\suf_J(\tau)\cap C|=f_w(v)$.
\end{lemma}
\begin{proof}
Write
$(2^{m_0}-\tau)\bmod 10^J=W_s+10^s V_0$, where $W_s$ is the fixed low
word. Since $J\le 2s$, the binomial theorem gives
\[
 2^{m_0+tP_s}-\tau\equiv W_s+10^s V_0+2^{m_0}5^sHt\pmod{10^J}.
\]
Indeed the discarded terms are divisible by both $5^J$ and $2^J$.
Thus the next $w$ digits form the representative of
$V_0+2^wct\bmod10^w$ with $c=2^{m_0-J}H$. Write $V_0=v+2^w d$.
The representative equals $v+2^w(ct+d\bmod Q)$. The map
$t\mapsto ct+d$ permutes the residues modulo $Q$.
\end{proof}

At precision $10^{2s+w}$ one more term of the binomial expansion
can contribute. For a nonzero integer $F$ write $v_5(F)$ for the
exponent of 5 in $F$. Cancelling the factors of 5 in a frequency
$F/10^{b'}$ leaves a power of 5 with exponent $b'-v_5(F)$ in the
denominator when $v_5(F)<b'$.

\begin{lemma}[completion of a Fourier sum]\label{lem:completion}
Let $1\le b'\le 2s+w$ and $F\in\Z\setminus\{0\}$. Suppose
$k=b'-v_5(F)=2s+q$ with $1\le q\le w$. For some $A'$ with $5\nmid A'$,
\[
 \left|\sum_{m\in\suf_J(\tau)\cap C}\ee(F2^m/10^{b'})\right|
    \ll (1+w)\max_{B\bmod Q}|W_{w,v}(A',B,q)|.
\]
\end{lemma}
\begin{proof}
Put $A=2^{m_0-b'}F/5^{v_5(F)}$, a unit at 5. The phase along the
progression is $\ee_{5^k}(A(1+5^sH)^t)$. Since $k\le3s$, terms of degree
three and above vanish modulo $5^k$. Up to a constant factor of
modulus one the phase is
\[
 \ee(\beta t)\,\ee_{5^q}\!\left(AH^2\tbinom{t}{2}\right),
 \qquad \beta=AH/5^{s+q}.
\]
The quadratic factor is $Q$-periodic because $Q$ is odd and $5^q\mid Q$.
We expand the linear factor on $0\le t<Q$ in characters modulo $Q$.
In fact, for any segment $I$ of at most $Q$ consecutive integers, the
coefficient at $a\bmod Q$ has the bound
\[
 \left|Q^{-1}\sum_{t\in I}\ee((\beta-a/Q)t)\right|
 \le\min\left(1,\frac{1}{2Q\|\beta-a/Q\|}\right),
\]
where $\|x\|$ denotes distance to the nearest integer and the bound is
1 when this distance vanishes. This follows by summing a geometric
progression. Since the points $a/Q$ are evenly spaced, the sum of
these bounds is $O(1+\log Q)=O(1+w)$.
For each completed term substitute $t\equiv c^{-1}(y-d)\bmod Q$.
The quadratic coefficient is $A'=AH^2(2c^2)^{-1}\bmod5^q$ and the
linear terms give a character modulo $Q$. Lemma~\ref{lem:progression}
now gives the desired bound.
\end{proof}

\subsection{A positive test for overlapping triples}

For $j\ge3$ read the digits of an integer $x$ on its least nonnegative
residue modulo $10^j$. The fractional part $\{x/10^j\}$ begins with
the digits at indices $j-1,j-2,j-3$. If these belong to $D$, the first
is some $a\in D$ and the next two form a number at most 44. Allowing
for the remaining digits gives
\[
 \{x/10^j\}\in\mathcal I,\qquad
 \mathcal I=\bigcup_{a=0}^4[a/10,a/10+9/200].
\]
We use a positive trigonometric polynomial with mean 1 and a lower
bound greater than 1 on $\mathcal I$. Each factor in a product of
these tests increases the lower bound on words passing the test.
It also increases the sum of absolute Fourier coefficients. This
second quantity limits how many factors we can use before the error
from the nonconstant frequencies exceeds the constant term.

Set $\gamma=89/400$, the midpoint of the smallest interval containing
$\mathcal I$, and take
\begin{equation}\label{eq:test}
 p(\theta)=1+\frac{1}{1000}\sum_{k\in\mathcal F} a_k
                    \cos(2\pi k(\theta-\gamma)),
 \qquad \mathcal F=\{1,3,5,7,9,10,20,40\},
\end{equation}
where in increasing order of $k$ the coefficients $a_k$ are
\[
 (1115,-364,204,-150,180,131,-127,24).
\]
Put $B=3.295$ and $G=2.007$.
\begin{lemma}[digit test]\label{lem:paired}
The polynomial $p$ has mean 1 and $\sum_k|\widehat p(k)|=B$.
It is positive on the circle and satisfies $p(\theta)\ge G$ whenever
$\{\theta\}\in\mathcal I$.
\end{lemma}
\begin{proof}
The coefficient sum is $1+\sum |a_k|/1000=B$. The rational interpolation
check in Appendix~\ref{app:certs} gives lower bounds $0.00194$ on the
circle and $2.00774$ on $\mathcal I$.
\end{proof}

We now choose $w=\lfloor J/2\rfloor$, $b=2s+w$ and
$h=\lfloor\eta w\rfloor$ with $\eta=3/50$. Multiplying the argument by
100 shifts the triple by two digits. Form the product
\[
 \mathcal P_h(\theta)=\prod_{i=0}^{h-1}p(100^i\theta).
\]
For $h\ge1$ the triples overlap in one digit and cover the
$2h+1$ indices $b-2h-1,\ldots,b-1$. Lemma~\ref{lem:paired} therefore
gives $\mathcal P_h((2^m-\tau)/10^b)\ge G^h$ for $m\in\both_J(\tau)$.

The frequencies in the product are $F=\sum_{i=0}^{h-1}\epsilon_i100^i$ with
$\epsilon_i\in\{0\}\cup\mathcal F\cup(-\mathcal F)$. Their representations
are unique because at the first differing index the difference of two
coefficients has absolute value between 1 and 80, so it cannot vanish
modulo 100. In particular the constant coefficient
is 1. Group the remaining terms by the first nonzero index $i$. Then
\begin{equation}\label{eq:mass-groups}
 \sum_{F\ \mathrm{in\ group}\ i}|\widehat{\mathcal P}_h(F)|=(B-1)B^{h-i-1},
 \qquad v_5(F)=2i+v_5(\epsilon_i)\in\{2i,2i+1\}.
\end{equation}
The first identity follows by multiplying coefficient sums. For the
second, $25$ divides every higher term after division by $100^i$, while
$25$ divides none of the allowed nonzero coefficients $\epsilon_i$.
Thus the first nonzero coefficient determines the modulus of the
quadratic term in Lemma~\ref{lem:completion}.

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Positivity outside the tested intervals and the lower bound on them give
\[
 G^h |\both_J(\tau)\cap C|
 \le \sum_{m\in\suf_J(\tau)\cap C}\mathcal P_h((2^m-\tau)/10^b).
\]
The constant term on the right contributes $f_w(v)$. At frequency $F$
the shift introduces the factor $\ee(-F\tau/10^b)$ of modulus one.
For group $i$ the quadratic index in Lemma~\ref{lem:completion} is
$q=w-v_5(F)$, which lies between 1 and $w$ for large $J$.
Use Theorem~\ref{thm:quadratic} with $A_0=6/5$ in place of $\Lambda$.
Since $w-q\le2i+1$ and $\lfloor q/2\rfloor\ge w/2-i-1$, the sum
at a single frequency in this group is
$\ll w\lambda^w A_0^{2i+1}g^{w/2-i-1}$. Multiplying by the coefficient
mass in \eqref{eq:mass-groups} and summing over $i$ bounds the absolute
value of the nonconstant contribution by
\begin{equation}\label{eq:pair-error}
 C_0 w\lambda^w B^h g^{w/2}
 \sum_{i=0}^{h-1}\left(\frac{A_0^2}{B g}\right)^i .
\end{equation}
By the exact checks in Appendix~\ref{app:certs},
\begin{equation}\label{eq:decay}
 \frac{A_0^2}{Bg}<1,\qquad
 \frac{\lambda}{\lambda_-} B^\eta (\rho/\lambda)^{1/8}<1 .
\end{equation}
The first inequality bounds the geometric sum independently of $h$.
Since $h\le\eta w$, dividing \eqref{eq:pair-error} by the lower bound
for $f_w(v)$ in \eqref{eq:fib-size} gives a relative error
\[
 \ll w\left(\frac{\lambda}{\lambda_-}B^\eta
                 (\rho/\lambda)^{1/8}\right)^w=o(1)
\]
uniformly in $v$. We obtain
$|\both_J(\tau)\cap C|\ll G^{-h}|\suf_J(\tau)\cap C|$.
Summing and applying \eqref{eq:actual-end} gives
$|\both_J(\tau)|\ll\lambda^J G^{-h}$.
Now $h=3J/100+O(1)$, $N=5^{J-1}$, $\log_5\lambda_->0.56932$
and $(3/100)\log_5 G>0.01298$. Substituting these estimates gives
the stated powers of $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-even}]
Write $m=n-1$ and fix an interval $[N,5N)$ as above. If $2^n$ has at most
$K$ odd digits, \eqref{eq:double} shows that at most $K$ positions of
$2^m$ have digits $\ge5$. Let $T$ be the set of their indices among
the $J+2h+1$ tested digits and put
\[
 \tau_T=5\sum_{i\in T}10^i.
\]
Subtracting $\tau_T$ causes no borrow. All the tested digits of
$2^m-\tau_T$ are now in $D$, so $m\in\both_J(\tau_T)$.
There are $O_K(J^K)$ choices of $T$, giving a bound $O_K(J^K N^\alpha)$
on this interval. As $\alpha<0.55635$, this is $O_K(N^{0.55635})$.
Sum over powers $N$ of 5 up to $X$, absorbing $m=0$ and finitely many
small intervals in the implied constant.
\end{proof}

\begin{remark}[a short verification]\label{rem:small}
The same calculation with $\rho=1.54$ and $\eta=1/20$ uses
$(d,M)=(3,40)$ in the fourth-moment estimate and $A_0=6/5$.
Both inequalities in \eqref{eq:decay} still hold, and
$\log_5\lambda-\tfrac1{40}\log_5G<0.55851$. This yields
$S_K(X)\ll_K X^{0.55851}$ with $40\cdot 5^3=5{,}000$ pairs
$(i,a)$ in \eqref{eq:operator}.
\end{remark}

\subsection{Moments on a block of higher digits}

We record a consequence of the quadratic bound for the finiteness
question in Section~\ref{sec:limits}. If all the digits of $2^m$ lie
in $D$, the fractional parts $\{2^m/10^j\}$ lie in a fixed arc of
length less than half a turn. Averages of the corresponding complex
exponentials must then stay away from zero. The following estimate
controls such averages among exponents passing the first test.

\begin{corollary}\label{cor:moments}
Let $1\le w\le J/2$, $s=J-w$ and let $C$ be a class modulo $P_s$
meeting $\suf_J(\tau)$. For integers $2s+\lceil w/3\rceil\le a\le b'\le2s+w$
put $h=b'-a+1$ and $Z_m=h^{-1}\sum_{j=a}^{b'}\ee(2^m/10^j)$.
For $r=1,2,3,4$ we have, uniformly in $C$ and $\tau$,
\[
 \frac{1}{|\suf_J(\tau)\cap C|}\sum_{m\in\suf_J(\tau)\cap C}|Z_m|^{2r}
        =d_r(h)+O(w5^{-0.01440 w}).
\]
Here $h^{2r}d_r(h)$ counts ordered pairs of $r$-tuples from
$\{0,\ldots,h-1\}$ with identical multisets of entries.
In particular $d_1(h)=1/h$ and $d_2(h)=(2h^2-h)/h^4$.
\end{corollary}
\begin{proof}
Expanding $Z_m^r\overline{Z_m}^r$ gives terms with phases
$\ee(F2^m/10^{b'})$, where $F=\sum_{i=0}^{h-1} c_i10^i$ and $c_i$
is the difference of two multiplicities. If the tuples have the same
multiset, the term is constant. Otherwise the first nonzero $c_i$
satisfies $1\le|c_i|\le4$, so $v_5(F)=i$. Since $b'-i\in[a,b']$,
the index $q=b'-i-2s$ in Lemma~\ref{lem:completion} is at least
$w/3$. Theorem~\ref{thm:quadratic} bounds the average of each such
term by $O(w5^{-0.01440w})$. The weights of the $h^{2r}$ terms sum to 1.
\end{proof}

The moment estimate also holds on $[X,2X)$ if we take
$J'=\lfloor\log_5 X\rfloor$ trailing digits, $w\le J'/2$ and $s=J'-w$.
Indeed $5Q/4\le X/P_s<25Q/4$, so a class modulo $P_s$ contains
between $Q$ and $7Q$ exponents in this interval. If the lowest $s$
digits pass, the affine condition in Lemma~\ref{lem:progression}
is periodic in $t$ with period $Q$, giving between $f_w(v)$ and
$7f_w(v)$ exponents that pass all $J'$ digits. Splitting the progression
into at most seven segments of length at most $Q$ and applying the
completion argument to each gives the same error after normalization.

\section{The largest residue class in a digit system}\label{sec:sharp}

We now determine the exponential growth rate of $M_j$. For this
question it is convenient to give equal probability to the allowed
digits. The fraction of words in a given residue class is then the mass
of a ball in the $p$-adic integers. We consider bases with a factor $p$ and a second prime factor.

Let $p$ be prime, let $e\ge1$ and $b_2\ge2$ be integers with
$p\nmid b_2$, and put $b=p^e b_2$. In this section $\D$ is a subset
of $\{0,\ldots,b-1\}$ with $|\D|\ge2$. For a word $w\in\D^k$ put
$[w]_b=\sum_{i=0}^{k-1}w_i b^i$. Define
\[
 M_k=\max_{u\bmod p^{ek}}
   \#\{w\in\D^k\mid [w]_b\equiv u\pmod{p^{ek}}\}.
\]
This agrees with Section~\ref{sec:reduction} when $b=10$, $p=2$
and $\D=D$. Let $\mu$ be the distribution on $\Zp$ of
$\sum_{i\ge0}a_i b^i$ for independent digits $a_i$ uniform on $\D$.
A ball of depth $t$ is a residue class $u+p^t\Zp$, where $t$ is a
nonnegative integer. Write $m(t)$ for the largest mass of such a ball.

\begin{theorem}\label{thm:dim}
With these equal digit probabilities,
\[
 \lim_{t\to\infty}\frac{-\log_p m(t)}{t}
    =\min\left(1,\frac{\log_p|\D|}{e}\right),
 \qquad
 \lim_{k\to\infty}M_k^{1/k}=\max\left(1,\frac{|\D|}{p^e}\right).
\]
\end{theorem}

The first limit is the $L^\infty$-dimension of $\mu$. Equal
probabilities matter. For example, take $p=2$, $b=6$ and give digits
0 and 1 probabilities $3/4$ and $1/4$. Parity determines each
successive digit, so the $2^k$ words have distinct residues modulo
$2^k$. The largest mass is $(3/4)^k$ and the dimension is
$\log_2(4/3)<1$.

\subsection{Consequences for decimal endings}

\begin{proof}[Proof of Theorem~\ref{thm:sharp} from Theorem~\ref{thm:dim}]
For $b=10$, $p=2$ and $\D=D$, we obtain
$M_j=(5/2)^{j+o(j)}$. If the set of indices of digits at least five
is $T$, subtracting $5\sum_{i\in T}10^i$ maps the corresponding
words bijectively to $\A_j$. Each residue class is translated to
one class. Thus the count for a given $T$ and residue is at most
$M_j\ll_\delta ((5/2)5^{\delta/2})^j$. The $O_K((j+1)^K)$ choices
of $T$ with $|T|\le K$ are absorbed by the remaining $5^{\delta j/2}$.
Taking $j=\lfloor\log_5 X\rfloor+2$ in Lemma~\ref{lem:reduce},
using \eqref{eq:double} and choosing $\delta=\e$ proves the assertion
about $S_K(X)$.
\end{proof}

For a second application let $\Omega_n$ denote the length-$n$ decimal
endings of $2^k$ for $k\ge n$, including leading zeros.
For a nonnegative, nonzero function $h$ on the ten digits,
Noda \cite{Noda} considers
\[
 \Psi_n(h)=\frac1n\log\left(\frac{1}{|\Omega_n|}
        \sum_{\omega\in\Omega_n}\prod_{i=0}^{n-1}h(\omega_i)\right),
 \qquad \log 0=-\infty .
\]
Writing $E$ and $O$ for the sums of $h$ over even and odd digits,
respectively, Noda proves $\limsup_n\Psi_n(h)\le\log(\max(E,O)/5)$.
His Problem~1 asks whether the right-hand side can be replaced by
$\log((E+O)/10)$. We obtain this bound for indicator functions.

\begin{corollary}\label{cor:noda}
For any $\D\subseteq\{0,\ldots,9\}$,
$\limsup_{n\to\infty}\Psi_n(\mathbf 1_{\D})\le\log(|\D|/10)$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:period} gives $|\Omega_n|=4\cdot5^{n-1}$, and all
words counted in the numerator are divisible by $2^n$. If $|\D|\ge2$,
their number is at most $M_n=(|\D|/2)^n\exp(o(n))$ by
Theorem~\ref{thm:dim}. Dividing by $|\Omega_n|$ gives the result.
For a singleton $\D=\{d\}$ with $d>0$, the repeated digit word
$d(10^n-1)/9$ has $2$-adic valuation $v_2(d)$, so it eventually fails
the divisibility condition. The zero word fails the unit condition
modulo 5. For the empty alphabet the numerator vanishes.
\end{proof}

\subsection{Masses of residue classes}

To prove Theorem~\ref{thm:dim}, we compare the largest mass with
finite moments. For a probability measure $\xi$ on $\Zp$ and $q>1$
write
\[
 Q_q(\xi,t)=\sum_{u\bmod p^t}\xi(u+p^t\Zp)^q,\qquad
 Q_q(t)=Q_q(\mu,t).
\]
Let $\pi_t$ denote reduction modulo $p^t$, and use counting measure
for norms on the finite groups. Thus $Q_q(\xi,t)$ is the $q$th power
of the $\ell^q$ norm of the projected measure. Write $a\cdot\xi$ for
the image of $\xi$ under multiplication by $a$, and let $\nu_n$ be the
uniform measure on the integers $[w]_b$ for $w\in\D^n$.

\begin{lemma}\label{lem:prelim}
For the digit distribution $\mu$ the following statements hold.
\begin{enumerate}
\renewcommand{\labelenumi}{(\alph{enumi})}
\item $\mu=\nu_n*(b^n\cdot\mu)$. The measures $\mu$ and $\nu_n$
agree on balls of depth $en$, so $m(en)=M_n/|\D|^n$.
\item The limits
\[
 \tau(q)=\lim_{t\to\infty}\frac{-\log_p Q_q(t)}{t},
 \qquad \sigma=\lim_{t\to\infty}\frac{-\log_p m(t)}{t}
\]
exist. For $D_q=\tau(q)/(q-1)$ and $s_*=\min(1,\log_p|\D|/e)$,
\[
 \sigma\le D_q\le\frac{q}{q-1}\sigma,\qquad \sigma\le s_* .
\]
\item Suppose $\xi=u_0\cdot\mu$ for a unit $u_0\in\Zp$. If $B'\subset B$
are balls of depths $t_2$ and $t_1$, respectively, with $t_2>t_1$ and
$\xi(B)>0$, then
\[
 \frac{\xi(B')}{\xi(B)}
       \le m\big(\max(0,t_2-e\lceil t_1/e\rceil)\big).
\]
\item For $C=\lceil\log_p b\rceil+1$, the integers $[w]_b$ with
$w\in\D^n$ are distinct modulo $p^{Cn}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Splitting the random series after $n$ digits gives the convolution
in (a). The tail lies in $p^{en}\Zp$, so it leaves the first $en$
residue digits unchanged.

For (b), take a ball $I$ of depth $ek$ with $\mu(I)>0$ and let
$\nu_k^I$ be $\nu_k$ restricted to $I$ and divided by $\mu(I)$.
The conditional distribution of $\mu$ on $I$ is
$\nu_k^I*(b^k\cdot\mu)$. At depth $e(k+l)$ this is a mixture of
translates of the distribution at depth $el$ multiplied by the unit
$b_2^k$ and embedded in $I$. Translations and multiplication by a unit
preserve the norms. The triangle inequality in $\ell^q$ and
$\ell^\infty$ therefore gives
\[
 Q_q(e(k+l))\le Q_q(ek)Q_q(el),\qquad
 m(e(k+l))\le m(ek)m(el).
\]
For the first inequality we sum the conditional bounds with weights
$\mu(I)^q$. For the second we take the maximum after multiplying by
$\mu(I)$. Fekete's lemma applied to the logarithms gives both limits
along multiples of $e$. Both $m(t)$ and $Q_q(t)$ are nonincreasing under refinement,
so the limits hold at all depths.
Now $m(t)^q\le Q_q(t)\le m(t)^{q-1}$ gives the comparison with $D_q$.
The bound $M_k\ge\max(1,|\D|^k/p^{ek})$ gives $\sigma\le s_*$.

For (c), put $k=\lceil t_1/e\rceil$. If $t_2\le ek$ use $m(0)=1$.
Otherwise split $\xi=(u_0\cdot\nu_k)*(u_0b^k\cdot\mu)$. A prefix
outside $B$ cannot reach $B'$ because the tail lies in $p^{ek}\Zp$.
The prefixes in $B$ have total mass $\xi(B)$, and each sends at most
a fraction $m(t_2-ek)$ of its mass to $B'$.

For (d), the words give distinct integers in $[0,b^n)$ and
$b^n<p^{Cn}$.
\end{proof}

\subsection{From additive energy to small sumsets}

Suppose the largest mass decays more slowly than Theorem~\ref{thm:dim}
predicts. We will find a ball containing many distinct prefixes whose
convolution with the tail barely decreases its $\ell^q$ norm.
After restricting the tail to points of comparable mass, this gives
two sets with many repeated sums. We first prove the estimates needed
to turn these repetitions into a bound for the size of a sumset.

Let $A,B,H$ be finite nonempty subsets of an abelian group. Write $r_{A+B}(z)$ for the number of ordered pairs
$(a,b)\in A\times B$ with $a+b=z$. The additive energy is
\[
 E(A,B)=\sum_z r_{A+B}(z)^2
       =\sum_{b,b'\in B}|A\cap(A+b-b')|.
\]
We use two forms of the Balog--Szemer\'edi--Gowers argument. The first
one keeps the selected set inside a single neighbourhood. This will
ensure that each of its translates used in the second lemma has a
large overlap with $A$.

\begin{lemma}\label{lem:bsg1}
Let $\mathcal E\subseteq H\times H$ be symmetric with
$|\mathcal E|\ge\beta|H|^2$, $0<\beta\le1$. Suppose
$W=\{x-y\mid (x,y)\in\mathcal E\}$ satisfies $|W|\le M_0|H|$.
There are $h_0\in H$ and $H^*\subseteq\{x\mid(x,h_0)\in\mathcal E\}$
such that
\[
 |H^*|\ge(\beta/3)|H|,\qquad
 |H^*-H^*|\le147456\, M_0^4\beta^{-6}|H^*|.
\]
\end{lemma}
\begin{proof}
Call an ordered pair bad if it has fewer than $\gamma|H|$ common
neighbours, where $\gamma=\beta^2/128$. Choose $h_0$ uniformly from
$H$, let $U$ be its neighbourhood and let $B(U)$ count bad pairs in
$U^2$. A bad pair belongs to $U^2$ with probability at most $\gamma$.
Since $\mathbb E|U|\ge\beta|H|$,
\[
 \mathbb E\big[|U|^2-8B(U)\big]
     \ge(\beta^2-8\gamma)|H|^2=\tfrac{15}{16}\beta^2|H|^2 .
\]
Choose $h_0$ attaining at least this value. Then $B(U)\le|U|^2/8$
and $|U|\ge\sqrt{15}\,\beta|H|/4$. At least half the vertices in
$U$ have at most $|U|/4$ bad partners in $U$. Take these vertices
as $H^*$.

For $x,y\in H^*$ at least $|U|/2$ vertices $z\in U$ form good pairs
with both $x$ and $y$. Choosing a common neighbour of $x,z$ and one
of $z,y$ gives at least $(\beta/3)\gamma^2|H|^3$ walks
$x,u_1,z,u_2,y$. Fix one pair $x,y$ for each difference in $H^*-H^*$.
The four successive edge differences lie in $W$ and sum to $x-y$.
They determine the walk for the chosen endpoints, and different
endpoint differences give disjoint collections of quadruples. Thus
\[
 |H^*-H^*|\,(\beta/3)\gamma^2|H|^3\le |W|^4 .
\]
Substituting $\gamma$ and $|H|\le3|H^*|/\beta$ gives the result.
\end{proof}

\begin{lemma}\label{lem:bsg2}
Suppose $E(A,B)\ge\alpha|A||B|^2$ and $|A|\le L|B|$, where
$0<\alpha\le1$ and $L\ge1$. For each integer $r\ge1$ there are
$A'\subseteq A$ and a set $\widetilde H$ such that
\[
 |A'|\ge c_r|A|,\qquad |\widetilde H|\ge c_r|B|,\qquad
 |A'+\widetilde H|\le C_r L^{4/r}|A'|.
\]
We may take $c_r\ge(\alpha/C_0)^{C_0^r}$ and
$C_r\le(C_0/\alpha)^{C_0^r}$ for an absolute constant $C_0$.
\end{lemma}
\begin{proof}
Put $\alpha_0=\alpha$, $\alpha_{j+1}=\alpha_j^2/4$,
$M_0=\max(L^{1/r},2/\alpha_r)$ and $H_0=B$. Given $H_j$ with
$E(A,H_j)\ge\alpha_j|A||H_j|^2$, define
\[
 \mathcal E_j=\{(h,h')\in H_j^2\mid
        |A\cap(A+h-h')|\ge(\alpha_j/2)|A|\},
 \qquad W_j=\{h-h'\mid (h,h')\in\mathcal E_j\}.
\]
The energy identity gives $|\mathcal E_j|\ge(\alpha_j/2)|H_j|^2$.
Since $\sum_w|A\cap(A+w)|=|A|^2$, we have $|W_j|\le2|A|/\alpha_j$.

If $|W_j|>M_0|H_j|$, set $H_{j+1}=W_j$. Each $w\in W_j$ contributes
at least $(\alpha_j/2)|A|$ pairs with sum in $A$. Cauchy--Schwarz gives
\[
 E(A,W_j)\ge\frac{1}{|A|}\left(\sum_{z\in A}r_{A+W_j}(z)\right)^2
       \ge\alpha_{j+1}|A||W_j|^2.
\]
If we reach $j=r$, then $|H_r|\ge L|B|\ge|A|$ and
$|W_r|\le(2/\alpha_r)|H_r|$. Hence the iteration stops at some
$j\le r$ with $|W_j|\le M_0|H_j|$.

Apply Lemma~\ref{lem:bsg1} to $\mathcal E_j$ with $\beta=\alpha_j/2$
and put $\widetilde H=H^*-h_0$. We have
$|\widetilde H|\ge(\alpha_j/6)|B|$. For each $h\in\widetilde H$ at
least $(\alpha_j/2)|A|$ elements $a\in A$ satisfy $a+h\in A$.
Let $A'$ consist of the elements $a\in A$ for which this holds for
at least $(\alpha_j/4)|\widetilde H|$ choices of $h$. Counting pairs
gives $|A'|\ge(\alpha_j/4)|A|$.

Fix a representation $z=a+h'$ of each $z\in A'+\widetilde H$.
For each admissible $h$ for $a$, the identity
$z=(a+h)+(h'-h)$ gives a distinct representation in
$A+(\widetilde H-\widetilde H)$. Hence
\[
 |A'+\widetilde H|\,(\alpha_j/4)|\widetilde H|
       \le |A|\,|\widetilde H-\widetilde H|.
\]
By Lemma~\ref{lem:bsg1} the ratio $|A'+\widetilde H|/|A'|$ is
$\ll\alpha_j^{-8}M_0^4\ll\alpha_r^{-12}L^{4/r}$. Since
$\alpha_r=4(\alpha/4)^{2^r}$, these estimates give the stated constants.
\end{proof}

We will add the same set $H$ repeatedly. Write $kH$ for the sum of
$k$ copies of $H$, with $0H=\{0\}$. The following version of
Pl\"unnecke's inequality retains a fixed fraction of the first set.

\begin{lemma}\label{lem:plun}
If $|A'+H|\le K|A'|$, then for each integer $k\ge1$ some
$A_1\subseteq A'$ with $|A_1|>|A'|/2$ satisfies
$|A_1+kH|\le(2K)^k|A_1|$.
\end{lemma}
\begin{proof}
For a nonempty $R\subseteq A'$ choose a nonempty $X\subseteq R$
minimizing $\kappa=|X+H|/|X|$. We recall the argument of
Petridis \cite{Pet}. For finite $F$ we have
$|X+F+H|\le\kappa|X+F|$. Indeed, when adjoining $f$ to $F$ put
$Y=\{x\in X\mid x+f\in X+F\}$. The size of $X+F$ increases by
$|X|-|Y|$, while that of $X+F+H$ increases by at most
$|X+H|-|Y+H|\le\kappa(|X|-|Y|)$. Induction from the empty set proves
the inequality. Taking $F=(i-1)H$ for $1\le i\le k$ gives
$|X+kH|\le\kappa^k|X|$.

Start with $R=A'$ and remove such a minimizing set $X$ while
$|R|\ge|A'|/2$. At each step $\kappa\le|R+H|/|R|\le2K$.
Taking the union of the removed sets and summing their bounds proves
the lemma.
\end{proof}

\subsection{Lifts of residue classes}

In $\Z/p^M\Z$ a sumset can grow because one of its residue classes
has many lifts to a higher modulus. We use two facts to measure that
growth. Repeated addition fills a whole block of digits if each
summand has two choices for the first digit. We can also pass to a
subset where the number of choices is comparable across all classes
at a given depth.

\begin{lemma}\label{lem:kneser}
Let $s\ge1$ and let $S_0$ be a nonempty subset of $\Z/p^s\Z$.
If each of $F_1,\ldots,F_{p^s}\subseteq\Z/p^s\Z$ meets at least two
classes modulo $p$, then $S_0+F_1+\cdots+F_{p^s}=\Z/p^s\Z$.
\end{lemma}
\begin{proof}
Suppose $U$ is nonempty and proper. For $x,y\in F_i$ with $p\nmid x-y$,
the translates $U+x$ and $U+y$ differ, since equality would make $U$
invariant under the generator $x-y$. Each addition increases the size
by at least one until the group is full.
\end{proof}

For $E\subseteq\Z/p^M\Z$ and $0=t_0<\cdots<t_L=M$, form a tree
whose vertices at level $\ell$ are the residues $\pi_{t_\ell}(E)$.
The children of a residue are its lifts in $\pi_{t_{\ell+1}}(E)$.
The elements of $E$ are the leaves.

\begin{lemma}\label{lem:reg}
Suppose $E$ is nonempty and the lengths $t_{\ell+1}-t_\ell$ are at
most $2s$ for an integer $s\ge1$. There is $E'\subseteq E$ with
\[
 |E'|\ge (3s\log_2 p)^{-L}|E|
\]
such that at each level $\ell<L$ the number of children of each vertex
in the tree of $E'$ belongs to $[R_\ell,2R_\ell)$ for some power of
two $R_\ell\ge1$.

If $t_j=js$ for all $j$, we can instead retain at least
$(2s^2\log_2 p)^{-M/s}|E|$ leaves and require the following additional
property. For each $j$ with $R_j\ge2$ there is an $r_j\in\{0,\ldots,s-1\}$
such that, for each parent at depth $js$, its children agree modulo
$p^{js+r_j}$ and meet at least two classes modulo $p^{js+r_j+1}$.
\end{lemma}
\begin{proof}
Process levels from $L-1$ down to 0. At level $\ell$, group the
surviving parents by the interval $[2^a,2^{a+1})$ containing their
number of children. Keep a group with the largest total number of
descendant leaves and delete the other parents and their descendants.
The surviving vertices at deeper levels keep all their previously
retained children. There are at most
$1+\lfloor 2s\log_2 p\rfloor\le3s\log_2 p$ groups per level.

For blocks of length $s$, subdivide each group with $a\ge1$ by the
index $r_j$ of the first digit at which the children differ. Parents
with one child form a single group. There are now at most
$1+s\lfloor s\log_2 p\rfloor\le2s^2\log_2 p$ groups per level.
Multiplying the fractions retained at successive levels gives the bounds.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:dim}}

Suppose $\sigma<s_*$. Since $D_q\to\sigma$ by
Lemma~\ref{lem:prelim}(b), we can use a large fixed $q$ to compare
two estimates for the mass of a single residue. We will first find a
set of residues of comparable mass that grows little when added to a
large set. The lift counts will then force the mass to decrease too
quickly along some path in this set.

\paragraph{Choice of parameters.}
Take $C$ from Lemma~\ref{lem:prelim}(d). For $q\ge2$ write
\[
 \eta=\log_p|\D|-eD_q,\qquad
 \eta'=\frac{3\eta}{4(C-e)}.
\]
As $q\to\infty$ both quantities tend to positive limits, and
$1-\sigma>0$. Fix $q$ large enough that $\eta>0$ and
\begin{equation}\label{eq:q}
 D_q-\sigma<\tfrac1{100}\eta'(1-\sigma).
\end{equation}
Choose $0<\e<\eta'(1-\sigma)/100$ and then $L_0\ge1$ such that
$m(t)\le p^{-(\sigma-\e)t}$ for $t\ge L_0$. Choose a block length
$s$ large enough that
\[
 \frac{4\log_p(3s^2\log_2 p+4)}{s}<\e,\qquad
 \frac{L_0+4e}{s}<\e .
\]
Put $k=p^s$ and choose an integer $r$ with $4k/r<\e$. Keep these
parameters fixed while $n\to\infty$ through multiples of $es$.
Then $M=(C-e)n$ is divisible by both $e$ and $s$. In what follows a factor $p^{-o(M)}$ in a lower
bound means a loss of at most $p^{\delta M}$ for each fixed $\delta>0$
and all sufficiently large $M$.

\paragraph{A ball containing many prefixes.}
At depth $en$, let $I$ range over balls of positive $\mu$-mass. Write
$\nu_n^I$ for the conditional prefix measure as in
Lemma~\ref{lem:prelim}. Define
\[
 p_I=\frac{\mu(I)^q}{Q_q(en)},\qquad
 g(I)=\frac{Q_q(\nu_n^I*(b^n\cdot\mu),Cn)}{Q_q(M)} .
\]
The $p_I$ sum to 1 and $g(I)\le1$ by the conditional norm bound in
the proof of that lemma. Splitting the sum at depth $Cn$ according
to the containing ball at depth $en$ gives
\[
 \sum_I p_I g(I)=\frac{Q_q(Cn)}{Q_q(en)Q_q(M)}=p^{-o(M)}.
\]
Indeed, $\log_p Q_q(t)=-\tau(q)t+o(t)$ and $Cn=en+M$.

Balls with $\mu(I)<p^{-enD_q-\eta n/4}$ have total weight
\[
 \sum_{\text{such }I}p_I
 \le \frac{p^{-(q-1)(enD_q+\eta n/4)}}{Q_q(en)}
 =p^{-(q-1)\eta n/4+o(n)}.
\]
This follows by bounding $\mu(I)^{q-1}$ and summing the remaining
factor $\mu(I)$. Hence some other ball $I^*$ has $g(I^*)\ge p^{-o(M)}$.
Translate $I^*$ by the negative of a representative and divide by
$p^{en}$. Modulo $p^M$ the conditional prefix measure becomes the
uniform probability $\theta$ on a set $B_0$. The prefixes are distinct
at depth $Cn$ by Lemma~\ref{lem:prelim}(d), and their original weights
are equal. Consequently
\[
 |B_0|=|\D|^n\mu(I^*)\ge p^{3\eta n/4}=p^{\eta'M}.
\]
The rescaled tail has distribution $\lambda_M$, the projection of
$b_2^n\cdot\mu$ to $\Z/p^M\Z$. The estimate for $g(I^*)$ reads
\begin{equation}\label{eq:conv}
 \|\theta*\lambda_M\|_q\ge p^{-o(M)}\|\lambda_M\|_q,\qquad
 \|\lambda_M\|_q^q=Q_q(M).
\end{equation}

\paragraph{Residues of comparable mass.}
The atoms of $\lambda_M$ of mass at most $p^{-2M}$ have total mass
at most $p^{-M}$. Their contribution to the norm on the left of
\eqref{eq:conv} is at most $p^{-M}$, which is exponentially smaller
than $\|\lambda_M\|_q\ge p^{-M(1-1/q)}$. Divide the remaining atoms
into $O(M)$ ranges of the form $(\alpha,2\alpha]$ with $\alpha$ a
power of two. By the triangle inequality, one range gives a set
$A_0=\{x\mid\alpha<\lambda_M(x)\le2\alpha\}$ with
\[
 p^{-o(M)}\|\lambda_M\|_q
 \le \|\theta*(\lambda_M|_{A_0})\|_q
 \le \|\lambda_M|_{A_0}\|_q
 \le 2\alpha |A_0|^{1/q}.
\]
Here the restriction $\lambda_M|_{A_0}$ retains its original masses.
In particular $|A_0|\alpha^q\ge p^{-o(M)}Q_q(M)$.

At $z$ the restricted convolution is at most
$2\alpha\,r_{A_0+B_0}(z)/|B_0|$. Since $q\ge2$ and
$r_{A_0+B_0}(z)\le |B_0|$, summing the $q$th powers gives
\[
 p^{-o(M)}Q_q(M)
 \le \left(\frac{2\alpha}{|B_0|}\right)^q
       |B_0|^{q-2} E(A_0,B_0).
\]
Using $Q_q(M)\ge |A_0|\alpha^q$ now gives
$E(A_0,B_0)\ge p^{-o(M)}|A_0||B_0|^2$.

\paragraph{A bound for repeated sums.}
Apply Lemma~\ref{lem:bsg2} with $L=p^M$ and with the energy
fraction $E(A_0,B_0)/(|A_0||B_0|^2)$ as its parameter $\alpha$.
Since $r$ is fixed, $1/c_r$ and $C_r$ are at most $p^{o(M)}$. We obtain $A'\subseteq A_0$ and $\widetilde H$ with
\[
 |A'|\ge p^{-o(M)}|A_0|,\quad
 |\widetilde H|\ge p^{\eta'M-o(M)},\quad
 |A'+\widetilde H|\le p^{4M/r+o(M)}|A'|.
\]
By Lemma~\ref{lem:plun} there is $A_1\subseteq A'$ with
$|A_1|>|A'|/2$ and
\begin{equation}\label{eq:upper-sum}
 |A_1+k\widetilde H|
 \le p^{4kM/r+o(M)}|A_1|\le p^{3\e M/2}|A_1|
\end{equation}
for large $M$. The last inequality uses $4k/r<\e$.

\paragraph{Blocks with two choices at their first digit.}
Write $m=M/s$. Apply the second part of Lemma~\ref{lem:reg} to
$\widetilde H$ at depths $js$, $0\le j\le m$. Our choice of $s$
leaves a subset $H_1$ with $|H_1|\ge p^{(\eta'-2\e)M}$ for large $M$.
In a block with $R_j=1$ all parents have one child. In any other
block they have at most $p^s$ children. Multiplying these upper
bounds shows that at least $(\eta'-2\e)m$ blocks have $R_j\ge2$.

For such a block let $r_j$ be the common first index of splitting
from Lemma~\ref{lem:reg}, and consider $I_j=[js+r_j,js+r_j+s)$.
Discard the last block if its interval extends past $M$. For large
$m$ at least $3\eta'm/4$ blocks remain since $\e<\eta'/100$.
Of the remaining indices $j$, take either all even or all odd ones,
whichever gives the larger set $\mathcal J$. The intervals for $j\in\mathcal J$ are disjoint, with
total length
\[
 G=s|\mathcal J|\ge 3\eta'M/8 .
\]
At the beginning of each $I_j$, the lifts of each residue of $H_1$
to the end of $I_j$ have at least two choices for the first new digit.
Indeed, up to depth $js+r_j$ all children of the original parent at
depth $js$ still agree, and the next digit separates them.

\paragraph{Counting lifts of the sumset.}
Partition $[0,M)$ into the selected intervals $I_j$ and the remaining
gaps. Subdivide each gap into intervals of length $s$ and at most one
shorter interval. The parity choice gives at most $\lceil m/2\rceil+1\le m$
gaps for large $m$. Since at most $m$ intervals have full length $s$,
the partition has $L\le2m$ intervals with endpoints
$0=t_0<\cdots<t_L=M$. Apply the first part of Lemma~\ref{lem:reg}
to $A_1$ on this partition. It leaves $A''\subseteq A_1$ with
$|A''|\ge p^{-\e M}|A_1|$ by the choice of $s$.
Write $R(I)$ for the lower bound on the number of children of each
parent in $A''$ over an interval $I$ of the partition.

Consider a residue of $A''+kH_1$ at the start $t$ of an interval of
length $l$. Fix one representation of this residue as a sum of parent
residues. For a parent with representative $a$ in $[0,p^t)$, write
its children as $a+p^t x$ with $x\bmod p^l$. The carry from the chosen parent representatives translates
the set of possible sums of the $x$'s modulo $p^l$, leaving its
size unchanged.

On a gap interval, fixing a child for each of the $k$ summands from
$H_1$ and varying the child from $A''$ gives at least $R(I)$ lifts.
On $I_j$ each summand from $H_1$ has two choices distinct modulo $p$
in its new coordinate. Lemma~\ref{lem:kneser} with $k=p^s$ gives all
$p^s$ lifts. Hence
\[
 |A''+kH_1|\ge p^G\!\!\prod_{\text{gap intervals }I}R(I),
 \qquad |A''|\le 2^L\prod_{\text{all intervals }I}R(I).
\]
On the other hand, \eqref{eq:upper-sum} gives
$|A''+kH_1|\le p^{5\e M/2}|A''|$. Since $2^L\le p^{\e M/2}$
by the choice of $s$, cancellation of the factors for the gaps yields
\begin{equation}\label{eq:full}
 \prod_{j\in\mathcal J}R(I_j)\ge p^{G-3\e M}.
\end{equation}

\paragraph{The mass of a leaf.}
Follow a path in the tree of $A''$ from the root to a leaf $x^*$.
For each vertex use the full $\lambda_M$-mass of its residue class.
On $I_j$ choose a child of least mass among the retained children.
Its mass is at most $1/R(I_j)$ times the parent's mass.
On a gap interval choose any retained child. If the interval has
length $l\ge L_0+e$, Lemma~\ref{lem:prelim}(c) gives a mass ratio
at most $p^e p^{-(\sigma-\e)l}$, since rounding the initial depth
up to a multiple of $e$ loses fewer than $e$ digits.

For a gap interval of length below $L_0+e$ use the bound 1.
There are at most $m$ such intervals and at most $2m$ intervals in
all. The product of the mass ratios on the gaps is at most
\[
 p^{-\sigma(M-G)+\e M+2me+m(L_0+e)}
 \le p^{-\sigma(M-G)+2\e M}.
\]
Together with \eqref{eq:full} and $x^*\in A_0$ this gives
\[
 \alpha<\lambda_M(x^*)\le
           p^{-\sigma M-(1-\sigma)G+5\e M}.
\]
The lower bound on $|A_0|\alpha^q$ and the fractions retained in
$A''$ give
\[
 |A''|\alpha^q\ge p^{-\e M-o(M)}Q_q(M)
                  \ge p^{-(\tau(q)+4\e)M}
\]
for large $M$. Since $|A''|\alpha\le1$ and $q\ge2$, it follows that
$\alpha\ge p^{-(D_q+4\e)M}$. Comparing the two bounds for $\alpha$
and using $G\ge3\eta'M/8$ yields
\[
 D_q-\sigma\ge\tfrac38\eta'(1-\sigma)-9\e,
\]
contrary to \eqref{eq:q} and the choice of $\e$. Thus $\sigma=s_*$.
Finally $M_n=|\D|^n m(en)$ by Lemma~\ref{lem:prelim}(a), so
$M_n^{1/n}\to|\D|p^{-e s_*}=\max(1,|\D|/p^e)$.
\hfill$\square$

\section{Explicit bounds for a single trailing block}\label{sec:explicit}

The limit in Theorem~\ref{thm:dim} gives the growth rate of $M_j$
without an explicit multiplicative constant. To obtain such a constant,
return to the decimal operator $T$ of Section~\ref{sec:reduction}.
If $V>0$ depends on $u\bmod 2^t$ and $TV\le L V$, then
\[
 M_j\le C L^j,\qquad C=\max V/\min V,
\]
by applying $T^j$ to $1\le V/\min V$.

The choice $V=f_t$ measures how evenly the words in one class modulo
$2^t$ split between its two lifts modulo $2^{t+1}$. Let $a_t(u)$
count the words in $\A_t$ congruent to $u\bmod2^{t+1}$ and put
$D_t(u)=a_t(u)-a_t(u+2^t)$. Appending a new most significant digit $a$
adds $10^t a\equiv2^t a\pmod{2^{t+1}}$. To reach the class $u$,
a word counted by $a_t(u)$ needs one of the three even digits in $D$,
and a word counted by $a_t(u+2^t)$ needs one of the two odd digits.
Hence
\[
 Tf_t=f_{t+1}=\tfrac52 f_t+\tfrac12D_t,\qquad
 f_t(u)=a_t(u)+a_t(u+2^t).
\]
At $t=27$ the maximum of $|D_{27}(u)|/f_{27}(u)$ is
$8303/42040092251$. Thus \eqref{eq:fib-size} holds also with rates
$5/2\pm8303/(2\cdot42040092251)$ and suitable absolute constants.

For the upper bound we use a vector on the $2^{30}$ residue classes
modulo $2^{30}$. Appendix~\ref{app:certs} gives its construction and
the check of $TV\le LV$ on all $2^{31}$ classes modulo $2^{31}$.
The resulting constants satisfy
\[
 L=\tfrac{577622413095564}{231048964824564}<2.50000000448,\quad
 C<1.71490,\quad \log_5 L<0.56932344305 .
\]

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
Take $j=\lfloor\log_5N\rfloor+2$ in Lemma~\ref{lem:reduce}. Then
$P_j>N$ and, for integer $N$, the ceiling factor is 1. We may replace
a real $N$ by $\lfloor N\rfloor$ since the upper bounds increase
with $N$. With $\theta=0.56932344305$ we obtain
$M_j\le CL^2N^\theta<11N^\theta$.

For the second assertion assign weight 1 to digits in $D$ and weight
$z=1/j$ to the other five digits. Let $T_z$ sum over all ten digits
of the required parity with these weights. The value $(T_z^j1)(0)$
is the total weight of the words divisible by $2^j$. At most three
extra digits have the required parity, so
\[
 T_z V\le TV+3z\max V\le (L+3Cz)V .
\]
Each word counted by $F_{j,K}$ has weight at least $j^{-K}$. Iterating
the last inequality gives
\[
 F_{j,K}\le j^K C(L+3C/j)^j
 \le j^K C\exp(3C/L)L^j < 7.83\,j^K C L^j .
\]
Now $7.83\,CL^2<84$ and $j\le\log_5 N+2$. Lemma~\ref{lem:reduce}
gives the claimed bound.
\end{proof}

\section{Exponents with few nonzero base-5 digits}\label{sec:sparse}

For $m=r+4u$ with $r\in\{1,2\}$, define the weight of $u$ as the
number of nonzero digits in its base-$5$ expansion. We build $u$ from
its lowest digits and bound the index of the next nonzero digit in
terms of those already chosen.

\subsection{The first forbidden decimal digit}

A partial exponent $e$ can be smaller than the number of decimal
digits under consideration. For $j\ge1$ let $R_j(e)$ be the unique
integer in $[0,10^j)$ satisfying
\[
 R_j(e)\equiv0\pmod{2^j},\qquad R_j(e)\equiv2^e\pmod{5^j}.
\]
It depends on $e\bmod P_j$ and satisfies
$R_{j+1}(e)\equiv R_j(e)\pmod{10^j}$. When $e\ge j$ it is the
ordinary $j$-digit ending of $2^e$. At greater depths it describes
the ending shared by the exponents $m\equiv e\pmod{P_j}$ with $m\ge j$.

\begin{lemma}\label{lem:five}
For $e\ge1$, the first index $b(e)$ at which the compatible endings
$R_j(e)$ have a digit outside $D$ satisfies $b(e)\le e$.
Equality holds if and only if $2^e\in\A$.
\end{lemma}
\begin{proof}
At depth $e+1$ we have
\[
 R_{e+1}(e)=2^e+5\cdot10^e .
\]
The right-hand side is in range, is congruent to $2^e$ modulo
$5^{e+1}$ and equals $2^e(1+5^{e+1})$, a multiple of $2^{e+1}$.
Its digit at index $e$ is 5. The preceding $e$ digits contain all of
$2^e$ because $2^e<10^e$, with zeros filling any unused places.
\end{proof}

Suppose that $e$ contains the contribution of the already chosen
nonzero digits of $u$, and that the next nonzero digit has index $i$
and value $d$. Then $m>e$ and $m\equiv e\pmod{4\cdot5^i}$. If
$i\ge b(e)$, the exponents agree modulo $P_{b(e)+1}$ and
$m\ge b(e)+1$. Thus $2^m$ has the forbidden digit at index $b(e)$.
For a solution we must therefore have
\[
 i<b(e)\le e,\qquad e+4d5^i\le e+16\cdot5^{e-1}.
\]
Starting from 2 and iterating the increasing map $e\mapsto e+16\cdot5^{e-1}$
a total of $H$ times gives an effective bound for weight at most $H$.
This proves the finiteness assertion of Theorem~\ref{thm:sparse}.

\subsection{Exhaustion through weight twelve}

For the finite assertion we use $b(e)$ itself to restrict each
extension. A state $(e,j,h)$ records the current partial exponent,
the number $j$ of decimal digits already accepted, and the number $h$
of nonzero digits used in $u$. The initial states are $(1,1,0)$ and
$(2,1,0)$. At depth $j$ we choose the digit of $u$ at index $j-1$.
For its five possible values $d$ the exponents
\[
 e_d=e+dP_j=e+4d5^{j-1},\qquad 0\le d\le4,
\]
have the same accepted ending of length $j$. For a weight bound $H$,
apply the following rules.
\begin{enumerate}
\item If $h<H$, test $d=1,2,3,4$. For each $d$ whose digit at
decimal index $j$ in $R_{j+1}(e_d)$ lies in $D$, visit
$(e_d,j+1,h+1)$. Test these choices even if the unchanged exponent
fails at this index.
\item Test the digit at index $j$ in $R_{j+1}(e)$, including when
$h=H$. If it lies in $D$, continue with $(e,j+1,h)$. Otherwise
$j=b(e)$, so record $e$ as a solution if $j=e$ and stop this
continuation.
\end{enumerate}
For example, $R_2(1)=52$ ends the unchanged path at $e=1$, but
$d=1$ gives $e_1=5$ and $R_2(5)=32$, which passes. Higher base-$5$
digits cannot change a failed test at a lower depth. Each $u$ has
a unique expansion, and the zero choices check whether its current
prefix gives a solution. They stop by Lemma~\ref{lem:five}, while
each nonzero choice increases $h$. Thus the traversal is finite.

Table~\ref{tab:sparse} counts each partial exponent once, at a root
or after a nonzero choice. Continuing with zeros tests additional
digits of the same exponent. The search for $H=12$ returned the
positive solutions $1,2,5,10$.

\begin{table}[htbp]
\centering
\caption{Partial exponents $e=r+4u$ grouped by the number $h$ of
nonzero base-$5$ digits in $u$, with $h\le12$.
Tests with $d=0$ count decimal digits examined without changing $e$,
including the first failure. The units digit has index $j=0$.}
\label{tab:sparse}
\small
\begin{tabular}{rrrr}
\toprule
$h$ & Partial exponents & Tests with $d=0$ & Largest index $j$\\
\midrule
$0$ & $2$ & $3$ & $2$ \\
$1$ & $6$ & $22$ & $10$ \\
$2$ & $41$ & $98$ & $13$ \\
$3$ & $186$ & $348$ & $16$ \\
$4$ & $709$ & $1{,}442$ & $20$ \\
$5$ & $2{,}857$ & $5{,}641$ & $24$ \\
$6$ & $11{,}279$ & $22{,}719$ & $33$ \\
$7$ & $45{,}362$ & $90{,}830$ & $40$ \\
$8$ & $181{,}512$ & $362{,}726$ & $46$ \\
$9$ & $725{,}930$ & $1{,}450{,}559$ & $49$ \\
$10$ & $2{,}900{,}546$ & $5{,}798{,}016$ & $58$ \\
$11$ & $11{,}598{,}355$ & $23{,}191{,}880$ & $63$ \\
$12$ & $46{,}387{,}056$ & $92{,}784{,}771$ & $66$ \\
\bottomrule
\end{tabular}
\end{table}

We checked the traversal in two ways. The first calculation uses
\begin{equation}\label{eq:crt}
 R_l(e)=2^l\big(2^{e-l}\bmod 5^l\big)
\end{equation}
with the inverse of 2 for negative exponents. To obtain the other
four digits at a fixed depth $j$, adding $dP_j$ changes the digit at
index $j$ by $d$ times the even residue congruent to
$3\cdot2^{e-j}$ modulo 5. Indeed $(2^{P_j}-1)/5^j\equiv3\pmod5$
by induction from $P_1=4$ using $P_{j+1}=5P_j$. Expanding
$2^{dP_j}$ modulo $5^{j+1}$ and dividing the difference of the
endings by $10^j$ gives the stated residue modulo 5. The difference
after division is even since both endings are divisible by $2^{j+1}$.
The five lifts therefore give all digits of the forced parity.
At least two of these lie in $D$, so at least one nonzero choice
passes whenever $h<12$.

By Table~\ref{tab:sparse}, the largest decimal index tested was 66.
The largest index tested with $h<12$ was 63, so the highest
base-$5$ index at which we placed a nonzero digit was $63-1=62$.

The second calculation starts with $2^{r+P_{80}}\bmod10^{80}$ for
$r=1,2$ and multiplies by $2^{dP_j}\bmod10^{80}$ at each step.
It tests the resulting decimal digit directly. The initial exponents
give $R_{80}(r)$, so multiplication propagates $R_{80}(e)$ throughout
the traversal. No branch reached depth 80. Direct evaluation of
$2^m$ for $0\le m<320$ gave $m=0,1,2,5,10$, and a solution with
$m\ge320$ would have passed all 80 tests. The two calculations agreed
on all entries of Table~\ref{tab:sparse}. A third calculation applied
\eqref{eq:crt} separately to each candidate and agreed through weight 7.
These checks establish the finite assertion of Theorem~\ref{thm:sparse}.

\subsection{Blocks of nonzero digits for a smaller alphabet}

\begin{proposition}\label{prop:runs}
If $m>0$ and all digits of $2^m$ lie in $\{1,2\}$, write $m=1+4u$.
For fixed $H$ only finitely many such $u$ have at most $H$ maximal
runs of nonzero base-$5$ digits, with no bound on the run lengths.
\end{proposition}
\begin{proof}
The units digit must be 2. At each depth $j$ a unique word over
$\{1,2\}$ is divisible by $2^j$, since the required parity fixes
each digit. Consider two solutions with $2\le u_1<u_2$, the smaller
power having $j$ digits. Their $j$-digit endings coincide and their
exponents are at least $j$. Lemma~\ref{lem:period} gives
$u_2=u_1+h5^{j-1}$ with $h>0$.
Since $2\cdot16^{u_1}>10^{u_1}$, we have $j-1\ge u_1$.
Moreover $5^{u_1-1}>u_1$ for $u_1\ge2$, so the length of $u_1$ in base 5
is at most $u_1-1$. At least one zero therefore separates the digits of $u_1$ from the
digits of $h$ in $u_2$. The number of runs strictly increases with
each solution for $u\ge2$. The cases $u=0,1$ do not affect finiteness.
\end{proof}

\section{Search through exponent \texorpdfstring{$10^{21}$}{10 to the power 21}}\label{sec:comp}

We now search the full interval $0\le m\le10^{21}$, allowing any
base-$5$ expansion of $\lfloor m/4\rfloor$. To prove Theorem~\ref{thm:comp} it suffices to
check $0\le m<320$ directly and show that no $320\le m\le10^{21}$
has its last 80 digits in $D$. Indeed $2^{320}>10^{80}$.
We use the periodic endings $R_j(e)$ of Section~\ref{sec:sparse}.
Saye \cite{Saye} uses a related lifting search in base three.

\subsection{Residue classes and pruning}

Fix $N$. Besides the root at depth zero, a node is a pair $(j,e)$ with
\[
 1\le j\le80,\qquad 0\le e<P_j,\qquad e\le N,\qquad R_j(e)\in\A_j.
\]
It represents the class $m\equiv e\pmod{P_j}$. To form depth 1,
test the four residues modulo 4, of which 1 and 2 survive. From
$(j,e)$ with $j<80$, test $e'=e+dP_j$ for $d=0,1,2,3,4$.
Discard $e'>N$. For the remaining candidates retain $(j+1,e')$ if
\begin{equation}\label{eq:tree-test}
 2^{e'-j-1}\bmod5^{j+1}<5^{j+1}/2.
\end{equation}
By \eqref{eq:crt}, this inequality says $R_{j+1}(e')<5\cdot10^j$,
so the new digit is in $D$. The lower $j$ digits agree with $R_j(e)$.

Since $P_{j+1}=5P_j$, the five lifts partition the parent class and
each lift has a unique parent. All descendants have least nonnegative
representative at least $e'$, which justifies the cutoff. Thus a power
with $320\le m\le N$ passing the first 80 digits must follow the unique
path with representatives $m\bmod P_j$ to depth 80. The traversal
ends when there are no nodes left to extend or depth 80 is reached.

For reproduction, the search can maintain one residue
$Z=2^{e-j-1}\bmod 5^{81}$ at each node, starting with $Z=2^{-1}$ at
the root and $P_0=1$. For a candidate $d$, form
$V=Z\,2^{dP_j}\bmod5^{81}$, using $d=0,1,2,3$ at the root.
Test $V\bmod5^{j+1}$ in \eqref{eq:tree-test} and pass
$2^{-1}V\bmod5^{81}$ to each retained child. Precompute the multipliers
by starting with $2^{P_1}=16$ and raising to the fifth power when $j$
increases by one. This also handles representatives $e<j$ by modular
inversion.

\subsection{Results and checks}

Table~\ref{tab:tree} reports the full traversal at each bound $N$.
One node counts one residue class at one depth. For instance, an
exponent that passes 70 tests belongs to a counted class at each
of 70 positive depths. At $N=10^{21}$ the last occupied depth was 70,
with two classes there. No class reached depth 80. The direct check
below 320 gave $0,1,2,5,10$, proving Theorem~\ref{thm:comp}.

\begin{table}[htbp]
\centering
\caption{Search for $2^m$ with digits in $\{0,1,2,3,4\}$ for
$0\le m\le N$. Nodes count the root and all retained pairs
$(j,e)$. Depth is the largest $j$ reached, with one representative
$m$ shown at that depth. Wall time is in seconds for one traversal
with OpenMP configured for up to 20 threads.}
\label{tab:tree}
\small
\begin{tabular}{rrrrr}
\toprule
$N$ & Nodes & Wall time (s) & Depth & One exponent $m$\\
\midrule
$10^{15}$ & $738{,}324{,}433$ & $5.7$ & 51 & $243083206322090$\\
$10^{18}$ & $39{,}420{,}293{,}432$ & $179.8$ & 62 & $292238183722566222$\\
$10^{20}$ & $527{,}781{,}700{,}061$ & $2432.7$ & 66 & $34045425996412954649$\\
$10^{21}$ & $1{,}976{,}274{,}849{,}240$ & $9241.9$ & 70 & $204202333085976046065$\\
\bottomrule
\end{tabular}
\end{table}

The recorded wall times include construction of the tree to depth 11,
parallel traversal of the $18{,}056$ disjoint subtrees at that depth
and aggregation of their counts. They exclude precomputation of the
multipliers and printing of the results.

At $N=10^6$ a direct scan of the powers by decimal modular doubling
reproduced the class counts. For each of the four bounds in
Table~\ref{tab:tree}, direct enumeration of $W\in\A_j$ with $2^j\mid W$
and $5\nmid W$ reproduced the first 12 positive depths.
Two further implementations using different arithmetic agreed with
the counts at each depth for $N=10^{18}$ and $N=10^{15}$, respectively.
Direct modular exponentiation verifies the four displayed endings.
The next digits in order of increasing $N$ are $8,9,7,9$.

For $N=10^{18}$ and $26\le j\le48$, we have $P_j>N$, so each
retained class represents one exponent up to $N$. To compare counts
across depths, divide the number at depth $j$ by $N/2^j$, the scale
obtained by halving the count at each digit. The largest ratio in
this range is $108174\cdot2^{43}/10^{18}\approx0.95151$ at $j=43$,
and the smallest is $53688\cdot2^{44}/10^{18}\approx0.94449$ at
$j=44$. The comparison describes this finite search.

\section{The remaining finiteness question}\label{sec:limits}

\subsection{A sufficient fourth-moment estimate}

The second block in Theorem~\ref{thm:blocks} ends at decimal index
$\tfrac32J+O(1)$ for $N=5^{J-1}$. On this scale the binomial
expansion in Lemma~\ref{lem:completion} stops after the quadratic
term. Extending the test to a number of digits growing faster than
$J$ introduces higher powers of the progression parameter.

To see how a fourth-moment bound on a longer block would imply
finiteness, take
$h=\lceil N^{0.29}\rceil$, $b'=J+2h$ and put
\[
 Z_m=\frac1h\sum_{j=b'-h+1}^{b'}\ee(2^m/10^j).
\]
If $2^m\in\A$, then $\{2^m/10^j\}\in[0,4/9]$ for each $j$.
Multiplying each exponential by $\ee(-2/9)$ makes its real part
at least $\cos(4\pi/9)>0$, so $|Z_m|\ge\cos(4\pi/9)$.
Consequently the estimate
\begin{equation}\label{eq:target}
 \frac1{|\suf_J(0)|}\sum_{m\in\suf_J(0)}|Z_m|^4\ll h^{-2}
\end{equation}
would rule out all solutions in $[N,5N)$ for sufficiently large $N$.
Indeed, \eqref{eq:actual-end} gives $|\suf_J(0)|\ll N^{0.570}$,
so the unnormalized sum would be $O(N^{-0.010})$. A single solution
would contribute at least $\cos^4(4\pi/9)$.

For $h=\lceil N^{0.279}\rceil$, the analogue of \eqref{eq:target}
over $\both_J(0)$ whenever this set is nonempty would also suffice,
because
$|\both_J(0)|h^{-2}\ll N^{0.55635-0.558}$. Averaging
Corollary~\ref{cor:moments} over the classes $C$ gives a fourth
moment of order $h^{-2}$ on $\suf_J(0)$ for blocks of length
$h\asymp J$ in its stated range, with $w=\lfloor J/2\rfloor$.
Both proposed longer ranges remain beyond the quadratic argument.

\subsection{The size and continuation of a trailing block}

\begin{problem}[bounded density]
For the decimal digit measure on $\Z_2$ with equal weights on
$D=\{0,1,2,3,4\}$, is $M_j\le C(5/2)^j$ for some absolute $C$?
\end{problem}
Since $m(j)=M_j/5^j$, this is equivalent to asking whether $\mu$
has bounded density with respect to normalized Haar measure.
Indeed, a ball of depth $j$ has Haar measure $2^{-j}$, and domination
on all such balls gives domination on all Borel sets. A positive
answer would remove the subexponential loss in the largest residue
class. The exact exponential rate of $|\suf_J(0)|$, which counts
the endings attained by powers in a complete period, is a separate
open question.

An admissible ending $W$ of length $j$ has $W\in\A_j$, $2^j\mid W$
and $5\nmid W$. It extends by $r\ge1$ digits of value $Y\in\A_r$
if and only if $2^{j+r}\mid W+10^jY$, or equivalently
\[
 Y\equiv -W/10^j\pmod{2^r}\quad\text{in }\Z_2 .
\]
The rational number $-W/10^j$ has reduced denominator $5^j$, so
different endings give distinct targets, even across lengths.
Two targets differ modulo $2^r$ for some $r$, and the digits 0 and 1
can represent any residue modulo $2^r$ by successive parity choices.
Thus distinct endings have different sets of continuations.

For example, the exponents $28716527684727549$ and $139961797405090049$
agree modulo 20 and are both below $P_{26}$. Direct exponentiation
modulo $10^{41}$ shows that both 40-digit endings lie in $\A_{40}$
and their most significant 14 digits are $32110321314234$.
The next digits at index 40 are 0 and 8, respectively.

An infinite path of admissible endings cannot be eventually periodic.
If a block of length $r$ and value $A$ repeated above $W$, then for
all $k\ge1$ we would have
\[
 2^{j+kr}\mid W+10^j A\frac{10^{kr}-1}{10^r-1},
 \qquad
 2^{j+kr}\mid (10^r-1)W-10^j A .
\]
The second integer is nonzero modulo $10^j$, so its divisibility by
arbitrarily large powers of two is impossible. In particular, reading
from the units digit upwards, the language of admissible endings
contains no infinite regular sublanguage. A finite automaton accepting
infinitely many such words would have a nonempty loop on an accepting
path. Repeating the loop arbitrarily often and taking prefixes would
give an eventually periodic admissible path.

\subsection{The alphabet \texorpdfstring{$\{1,2\}$}{1 and 2}}

For digits in $\{1,2\}$ a single exponent class survives at each
depth, as in Proposition~\ref{prop:runs}. The classes determine
successive base-$5$ digits of one $5$-adic parameter $u$ for
$m=1+4u$. A solution of decimal length $j$ must match the first
$j-1$ digits of this parameter. Since $\lfloor m/4\rfloor$ has
$O(\log m)$ base-$5$ digits while $j$ grows linearly with $m$,
large solutions require long runs of zeros in that parameter.
Proposition~\ref{prop:runs} proves finiteness when the number of
nonzero blocks is bounded. Finiteness for this alphabet without a
block bound remains open.

\appendix
\section{Verification of the numerical bounds}\label{app:certs}

Theorem~\ref{thm:all-even} uses the calculation of $f_{19}$ and
$f_{20}$, the bounds on the polynomial \eqref{eq:test} and the
fourth-moment calculation with $(d,M)=(6,100)$. These give the
constants $\lambda_-,\lambda$ in \eqref{eq:level19}, $B,G$ in
Lemma~\ref{lem:paired} and $\rho$ in \eqref{eq:rates}. The smaller pair
$(3,40)$ gives Remark~\ref{rem:small}. The supremum estimate with
$(7,10)$ is used for Corollary~\ref{cor:moments}. We give the initial
values, updates and tests for each calculation. The comparisons use
integer or rational arithmetic.

\subsection{Bounds between samples}

Set $S=10^{10}$ and $R=4000$. We first enclose $\cos(2\pi j/R)$
for $0\le j<R$. Let $\pi_0=3.14159265359$ and
$x_j=2\pi_0\min(j,R-j)/R$. Form the integers
\[
 C_j=\left\lfloor S\sum_{k=0}^{12}\frac{(-1)^k x_j^{2k}}{(2k)!}
          \right\rfloor
\]
and extend them periodically with period $R$. Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ and the alternating sums of
lengths 12 and 13 give $0<\pi_0-\pi<10^{-11}$. The degree-25 term in
the Taylor expansion of the cosine vanishes. Since the angular error
is less than $10^{-11}$, the error before scaling and rounding is at
most $10^{-11}+\pi_0^{26}/26!<1/S$. Thus
$|C_j-S\cos(2\pi j/R)|<2$.

For a twice differentiable function $f$ on an interval of length $l$,
linear interpolation has error at most $l^2\sup|f''|/8$.
To bound $p$ in \eqref{eq:test}, compute
\[
 B_j=1000S+\sum_{k\in\mathcal F} a_k C_{k(j-890)}
       \qquad(0\le j<R),
\]
where $R\gamma=890$. The minimum over all indices is $19826942867$.
Over $400a\le j\le400a+180$ for $a=0,1,2,3,4$ the minimum is
$20077820817702$. These ranges include the endpoints of the five
intervals making up $\mathcal I$. Since $4\pi^2<40$, the combined
sample and interpolation error for $1000S\,p$ is bounded by
\[
 2\sum_k |a_k|+\frac{5S}{R^2}\sum_k k^2|a_k|=417882715.
\]
Subtracting this bound from each minimum and dividing by $1000S$
gives $p\ge0.0019409060152$ on the circle and
$p\ge2.0077402934987$ on $\mathcal I$.

For the interval bounds on $|\Phi|$ in \eqref{eq:operator},
$10M$ divides $R$ in all three calculations. For $0\le x\le10M$ put
$j=xR/(10M)$ and $A_x=S+2C_j+2C_{2j}$. Then $A_x$ approximates
$5S\Phi(x/(10M))$ with error at most 8. Since $|\Phi''|<80$ and
$|\Phi|\le1$, we can use $U_x=W_x/S$ in \eqref{eq:operator}, where
\[
 W_x=\min\left\{S,\left\lceil
 \frac{\max(|A_x|,|A_{x+1}|)+8}{5}\right\rceil+
 \left\lceil\frac{10S}{(10M)^2}\right\rceil\right\}
 \quad (0\le x<10M).
\]
Here we interpolate the signed function $\Phi$ before taking absolute
values.

\subsection{Integer vectors for the two norms}

Table~\ref{tab:transfer} specifies three vectors $V$, each indexed by
$0\le i<M$, $0\le a<5^d$. For a row $(i,a)$ write $a=5c+r$,
$0\le r<5$, and put $x=i+Mr$, $y=x+5M$. For $b=0,\ldots,4$ let
$u=c+5^{d-1}b$. Then $S D_{i,a+5^d b}(V)$ in \eqref{eq:operator}
is the integer
\[
 T_b=W_x V(\lfloor x/10\rfloor,2^{-1}u)
       +W_y V(\lfloor y/10\rfloor,2^{-1}(u-1)),
\]
where the residue arguments are reduced modulo $5^d$.

Start with all entries equal to the initial value in
Table~\ref{tab:transfer}. At each update use the preceding vector
for all rows and set
\[
 V_{\rm new}(i,a)=
 \begin{cases}
  \left\lfloor(\sum_b T_b^4)^{1/4}/S\right\rfloor & (p=4),\\
  \left\lfloor\max_b T_b/S\right\rfloor & (p=\infty).
 \end{cases}
\]
Two successive integer square roots and integer division by $S$
compute the first expression. After the specified updates, check
that all entries are positive and recompute the five $T_b$ in each
row. Using cross multiplication, compare
\[
 \frac{\sum_b T_b^4}{(S V(i,a))^4}\quad(p=4),\qquad
 \frac{\max_b T_b}{S V(i,a)}\quad(p=\infty)
\]
with the corresponding bound in Table~\ref{tab:transfer}.
The inequalities on this final vector prove \eqref{eq:witnesses}
without any assumption about convergence of the updates.

\begin{table}[htbp]
\centering
\caption{Parameters for the integer verification of $\mathcal R_p$.
Each vector has $M5^d$ entries with a common initial value.
The bound is a strict upper bound for the maximum over $(i,a)$ of
$((\mathcal R_pV)(i,a)/V(i,a))^4$ for $p=4$ and of
$(\mathcal R_pV)(i,a)/V(i,a)$ for $p=\infty$. The last column gives
a row attaining the maximum.}
\label{tab:transfer}
\small
\begin{tabular}{crrrrrrr}
\toprule
$p$ & $d$ & $M$ & Entries & Initial value & Updates & Bound & $(i,a)$\\
\midrule
$4$ & 3 & 40 & $5{,}000$ & $10^7$ & 16 & 1.54 & $(2,123)$\\
$4$ & 6 & 100 & $1{,}562{,}500$ & $10^7$ & 24 & 1.41 & $(0,2841)$\\
$\infty$ & 7 & 10 & $781{,}250$ & $10^{12}$ & 20 & 1.001 & $(0,28409)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Checks of the rates}

The comparisons of powers in Sections~\ref{sec:quadratic}
and~\ref{sec:blocks}, including the endpoint bounds for
\eqref{eq:normalized}, reduce to products $\prod_i b_i^{r_i}<1$
with positive rational bases and rational exponents. Raise each
product to the least common multiple of the exponent denominators
and clear the rational denominators. For example, with $\eta=3/50$
the two inequalities in \eqref{eq:decay} become
\[
 (6/5)^8\lambda < B^4\rho,\qquad
 (\lambda/\lambda_-)^{200}B^{12}(\rho/\lambda)^{25}<1 .
\]
For $\eta=1/20$ and $\rho=1.54$ the second comparison uses $B^{10}$
in place of $B^{12}$. The comparison $\alpha<0.55635$ in
Theorem~\ref{thm:blocks} is equivalent to
$\lambda^{20000}<G^{600}5^{11127}$.

\subsection{Word counts and the explicit one-block estimate}

For $t=19$ and $t=27$ start with $f_0=1$ and compute
$f_{j+1}=Tf_j$ on $0\le u<2^{j+1}$ for $0\le j\le t$.
For each digit $a$ of the required parity the input index is
$5^{-1}((u-a)/2)\bmod 2^j$. Compare the ratios
\[
 \frac{|2f_{t+1}(u)-5 f_t(u\bmod2^t)|}{f_t(u\bmod2^t)}
      \qquad(0\le u<2^{t+1})
\]
by cross multiplication. The maxima are $677/29883391$ for $t=19$
and $8303/42040092251$ for $t=27$.

For the estimate in Section~\ref{sec:explicit}, start with the single
entry $V_0(0)=2^{48}$. For $0\le j<30$ compute
$V_{j+1}(u)=\lfloor 2(TV_j)(u)/5\rfloor$ for $0\le u<2^{j+1}$.
Reduce the input indices modulo $2^j$ and keep the full integer
values of the entries. Starting with $V=V_{30}$, repeat the
simultaneous update
\[
 V_{\rm new}(u)=\left\lfloor\tfrac25
        \max\{(TV)(u),(TV)(u+2^{30})\}\right\rfloor
        \qquad(0\le u<2^{30})
\]
sixteen times. The minimum of the resulting vector is $212729121707205$
and the maximum is $364807976076022$. The largest ratio
$(TV)(u)/V(u\bmod2^{30})$ over $0\le u<2^{31}$ is
$577622413095564/231048964824564$.

For the bound on $\log_5 L$ and the comparison $3C/L<\log(7.83)$,
put $z=(x-1)/(x+1)$ for $x\ge1$. The series for the logarithm gives
\[
 0\le\log x-2\sum_{j=0}^{99}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{201}}{201(1-z^2)} .
\]
Applying these rational bounds to $L$, 5 and $7.83$ gives the
inequalities used in Theorem~\ref{thm:explicit}.

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the proof and to
write the Lean formalization. We directed the search, checked the proof
and take full responsibility for the manuscript.

\par\bigskip
{\small\noindent Bogdan Dumitru\\
Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
\textit{Email address:} \href{mailto:bogdan.dumitru@fmi.unibuc.ro}{\nolinkurl{bogdan.dumitru@fmi.unibuc.ro}}\par}
\end{document}